\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in,top=0.8in,bottom=0.8in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{booktabs}
\usepackage{longtable}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sufficient conditions for Hamilton cycles in 5-connected line graphs},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\theoremstyle{remark}

\title{Sufficient conditions for Hamilton cycles\\ in 5-connected line graphs}
\author{Vamshi Jandhyala}
\date{3 January 2027. Preprint; not peer reviewed}

\begin{document}
\maketitle
\vspace{-1em}

\begin{abstract}
Thomassen conjectured in 1986 that every 4-connected line graph is Hamiltonian. Kaiser and Vr\'ana proved that
every 5-connected line graph of minimum degree at least six is Hamiltonian, and whether the degree condition can be
dropped is open. The obstacle is the degree-five vertices, in the main case root edges joining a vertex of degree
four to a vertex of degree three. We give eight sufficient conditions for a 5-connected line graph to be
Hamiltonian that allow many such vertices. Among them: it suffices that the degree-five vertices contain no
independent set of size six; or that the links (edges between vertices of degree at least four, and vertices of degree at most three with exactly
two distinct neighbours) form a 3-edge-connected multigraph, or one with at most three components, each 3-edge-connected or a single vertex;
or that the points admit a hierarchy of mergers, each certified by a 3-edge-connected multigraph of the links and triples
contained in the union of the groups merged and meeting exactly two of them. For line graphs of simple $(4,3)$-biregular bipartite graphs, where every vertex has degree five, we give
criteria in terms of a set of skipped points: a partition inequality solved by a topological Hall argument, a
two-colour test that we show is sharp for a fixed skipped set, a partition theorem with a pre-joined set built on the
skeletal partitions of Kaiser and Vr\'ana, and a criterion for an exact transversal whose residual components form a
tree or at most three components. Theorems 2 to 8 each come with an infinite family of 5-connected line graphs that fails the minimum-degree,
essential-connectivity and 7-connectivity conditions of earlier theorems; the biregular families are 5-regular, and
two of them have roots of arbitrarily large girth. Two of the results are
computer-assisted through finite checks that were reproduced by independent programs.
\end{abstract}


\section{Introduction}\label{sec:intro}

A graph is \emph{Hamiltonian} if it has a cycle through every vertex. Thomassen \cite{Tho86} conjectured that every
4-connected line graph is Hamiltonian. Matthews and Sumner \cite{MS84} had conjectured that every 4-connected
claw-free graph is Hamiltonian, and Ryj\'a\v{c}ek's closure \cite{Ryj97} shows that the two conjectures are
equivalent. Many further equivalent forms are known; the survey of Broersma, Ryj\'a\v{c}ek and Vr\'ana \cite{BRV12}
collects them. Harary and Nash-Williams \cite{HNW65} showed that the line graph $L(G)$ of a graph $G$ with at least
three edges is Hamiltonian if and only if $G$ has a \emph{dominating closed trail}, a closed trail meeting every edge.

The strongest unconditional connectivity theorem is Zhan's \cite{Zha91}: every 7-connected line graph is
Hamiltonian, indeed Hamilton-connected. Kaiser and Vr\'ana \cite{KV12} proved that every 5-connected line graph of
minimum degree at least six is Hamiltonian (and Hamilton-connected). Later work replaced higher connectivity by
essential connectivity: 3-connected essentially 9-connected line graphs are Hamilton-connected
\cite{KV22}, and 5-connected essentially 8-connected line graphs are Hamilton-connected \cite{GLY23}. Kabela,
Ryj\'a\v{c}ek and Vr\'ana \cite{KRV26} reformulated the conjecture in terms of Tutte paths. The question whether every
5-connected line graph is Hamiltonian, the minimum-degree condition of \cite{KV12} removed, is open.

In a 5-connected line graph $X=L(G)$ every edge of $G$ has an end of degree at least four. An edge $uv$ of
multiplicity $\mu$ has degree $d_G(u)+d_G(v)-\mu-1$ in $X$, so a simple edge joining a vertex of degree four to a
vertex of degree three has degree five; these are the degree-five vertices that the arguments below must handle
(others arise, for instance, from an end of degree two). Write $D$ for the
set of degree-five vertices of $X$. In the proof of \cite{KV12} the minimum degree six is used essentially at one
place, a claim that excludes 3-hyperedges from 4-edge-cuts of the associated 3-hypergraph; it fails exactly at a
vertex of degree four with a neighbour of degree three that has three distinct neighbours. Every result below is a sufficient condition for
Hamiltonicity of a 5-connected line graph that tolerates such vertices, in number unbounded in all but the first.

\subsection{Results}

All roots are finite and loopless; parallel edges are allowed unless stated. Let $X=L(G)$ be 5-connected. Call the
vertices of $G$ of degree at least four \emph{points}; all other vertices of $G$ are independent. A vertex of degree
two or three with exactly two distinct neighbours gives a \emph{link} between them, as does an edge between two
points; a vertex of degree three with three distinct neighbours gives a \emph{triple}. A \emph{representation} chooses from each link or
triple one of its pairs or nothing; Section~\ref{sec:prelim} shows that a connected representation with every point
of even degree gives a Hamilton cycle of $X$. Figure~\ref{fig:rep} shows the mechanism on a small piece of a root.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05,
  pt/.style={circle,fill=black,inner sep=1.9pt},
  two/.style={circle,draw=black,fill=white,inner sep=1.6pt},
  three/.style={rectangle,draw=black,fill=black!25,inner sep=2.2pt},
  stub/.style={densely dashed,black!45},
  used/.style={line width=2.2pt,black},
  thin/.style={black!70}]
\foreach \dx/\lab in {0/left,6.6/right}{
 \begin{scope}[xshift=\dx cm]
  \coordinate (a) at (0,0); \coordinate (b) at (1.8,1.25); \coordinate (c) at (3.6,0);
  \coordinate (d) at (1.8,-1.35); \coordinate (w) at (2.9,0.95); \coordinate (t) at (1.8,-0.3);
  \draw[stub] (a)--++(-0.6,0.45) (a)--++(-0.6,-0.45) (b)--++(-0.35,0.6) (b)--++(0.35,0.6)
    (c)--++(0.6,0.45) (c)--++(0.6,-0.45) (d)--++(-0.6,-0.4) (d)--++(0,-0.7) (d)--++(0.6,-0.4);
 \end{scope}}
% left: the root
\draw[thin] (0,0)--(1.8,1.25) (1.8,1.25)--(2.9,0.95)--(3.6,0) (0,0)--(1.8,-0.3) (3.6,0)--(1.8,-0.3) (1.8,-1.35)--(1.8,-0.3);
\node[pt,label=left:$a$] at (0,0) {}; \node[pt,label=above left:$b$] at (1.8,1.25) {};
\node[pt,label=right:$c$] at (3.6,0) {}; \node[pt,label=left:$d$] at (1.8,-1.35) {};
\node[two,label=above right:$w$] at (2.9,0.95) {}; \node[three,label={[xshift=2pt]above:$t$}] at (1.8,-0.3) {};
\node at (1.8,-2.55) {root $G$};
% right: a representation lifted
\begin{scope}[xshift=6.6cm]
\fill[black!8] (0,0)--(3.6,0)--(1.8,-1.35)--cycle;
\draw[used] (0,0)--(1.8,1.25) (1.8,1.25)--(2.9,0.95)--(3.6,0) (3.6,0)--(1.8,-0.3)--(1.8,-1.35);
\draw[thin,line width=1pt,dash pattern=on 3pt off 1.5pt] (0,0)--(1.8,-0.3);
\node[pt,label=left:$a$] at (0,0) {}; \node[pt,label=above left:$b$] at (1.8,1.25) {};
\node[pt,label=right:$c$] at (3.6,0) {}; \node[pt,label=left:$d$] at (1.8,-1.35) {};
\node[two] at (2.9,0.95) {}; \node[three] at (1.8,-0.3) {};
\node at (1.8,-2.55) {representation, lifted};
\end{scope}
\end{tikzpicture}
\caption{Left: part of a root $G$. Black vertices are points (degree at least four; dashed stubs lead to the rest of
$G$). The edge $ab$ is a link, the degree-two vertex $w$ gives the link $bc$, and the degree-three vertex $t$ gives
the triple $acd$ (shaded on the right). The edge $at$ joins a vertex of degree four to one of degree three, so it is a
degree-five vertex of $X=L(G)$. Right: a representation chooses $ab$, $bc$ and the pair $cd$ of the triple (thick),
each lifted through its own vertex. If the chosen pairs form a connected graph with all point degrees even, an Euler
tour of the lift visits every point, so every root edge (such as the dashed $at$) has an endpoint on it, and
inserting those edges at their visits orders all edges of $G$ into a Hamilton cycle of $X$.}
\label{fig:rep}
\end{figure}

A small complete example: take nine points $0,\dots,8$, join consecutive points of a 9-cycle by an edge, and for each
$i\in\{0,1,2\}$ add two vertices of degree three adjacent to $i,i+3,i+6$. Every point has degree four, $X$ has 27
vertices, the 18 edges at the degree-three vertices have degree five in $X$, and $X$ is 5-connected
(\S\ref{r3-a-limit-on-the-method}). Choosing every link of the cycle and nothing from the triples is a connected
representation with all degrees two, so $X$ is Hamiltonian. The theorems below give conditions under which such a
representation exists when no single cycle does the work.

\begin{theorem}\label{thm:alpha}
If $\alpha(X[D])\le 5$, then $X$ is Hamiltonian; if $\alpha(X[D])\le 1$, then $X$ is Hamilton-connected. The same
conclusions hold if at most six (respectively two) vertices of degree four in $G$ have a neighbour of degree three.
\end{theorem}

\begin{theorem}\label{thm:links}
Let $F$ be the multigraph on the points formed by the edges between points and one link for each vertex of degree at
most three with exactly two distinct neighbours. If $F$ is 3-edge-connected, then $X$ is Hamilton-connected and
$X-Z$ is Hamiltonian for every set $Z$ of at most two vertices. If $F$ has at most three components, each
3-edge-connected or a single vertex, then $X$ is Hamiltonian.
\end{theorem}

\begin{theorem}\label{thm:blocks}
Let $G$ be a simple $(4,3)$-biregular bipartite graph, with points on the side of degree four. Suppose all but at
most six points can be covered by disjoint blocks of $5$, $8$ or $11$ points, each meeting exactly five incidences of
triples not contained in it, and such that no two triples inside a block of size $11$ share two points. Then $X$ is
Hamiltonian. (Computer-assisted.)
\end{theorem}

For the remaining results let $G$ be a simple $(4,3)$-biregular bipartite graph unless stated otherwise, so that
$X$ is 5-regular and $D=V(X)$. A set $S$ of points meeting each triple at most once is a set of \emph{skipped}
points: at each triple $sxy$ with $s\in S$ we keep the pair $xy$, which gives a graph $F$ on $U=V\setminus S$; $B$
denotes the triples disjoint from $S$.

\begin{theorem}\label{thm:skip}
Suppose every point of $U$ lies in at least two triples of $B$, that suppressing the vertices of degree two in the
incidence graph of $B$ gives a 3-edge-connected multigraph, and that for every partition of the components of $F$
into $p\ge2$ groups at least $14(p-1)$ triples of $B$ meet at least two groups. Then $X$ is Hamiltonian. The bound
$14(p-1)$ may be replaced by ``more than $14(p-2)-6$, and at least one''; the result extends to roots of mixed
degrees (\S\ref{r2-extension-to-mixed-root-degrees}).
\end{theorem}

\begin{theorem}\label{thm:merge}
Return to general roots. Start from the points as singleton groups; a set of current groups may be merged when the
links and triples inside their union that meet exactly two of the groups form a 3-edge-connected multigraph on them.
If some sequence of mergers ends in a single group, then $X$ is Hamilton-connected and $X-Z$ is Hamiltonian for every
set $Z$ of at most two vertices. Whether such a sequence exists can be decided in polynomial time.
\end{theorem}

Theorem~\ref{thm:merge} contains the first part of Theorem~\ref{thm:links} and removes its limit of three
components whenever the triples meeting exactly two components give a 3-edge-connected multigraph on them.

\begin{theorem}\label{thm:colours}
For a skipped set $S$, call the components of $F$ colours and retain triples of $B$ meeting at most two colours.
With pieces and the multigraphs $J$ (on pieces) and $K$ (on colours) defined in
\S\ref{r3-theorem-b-and-a-test-for-a-specified-skip}: if there are at least two colours, $J$ is 3-edge-connected and
$K$ is 4-edge-connected, then $G$ has a dominating closed trail avoiding $S$ and visiting $U$, so $X$ is
Hamiltonian. For a fixed $S$ the constant $4$ cannot be replaced by $3$ (a Petersen configuration).
\end{theorem}

\begin{theorem}\label{thm:prejoined}
Let $H$ be a hypergraph of links and triples and $C$ a nonempty set of points. If for every partition into at least
two parts, $r$ of them meeting $C$ and $a$ disjoint from $C$, the sum of the boundaries of the parts is at least
$2r+5a-3$, then every even set $W$ is the odd set of a representation that becomes connected after identifying $C$.
\end{theorem}

Theorem~\ref{thm:prejoined} gives two criteria (Corollaries~6.2 and~6.3): for mixed roots, a connected graph of
links covering every point of degree four whose removal leaves every cut splitting its vertex set crossed twice; and
for $(4,3)$-biregular roots, a skipped set whose surviving triples may meet three components of $F$.

\begin{theorem}\label{thm:transversal}
Let $S$ meet every triple exactly once, so that $F$ is a 4-regular multigraph; write $F_1,\dots,F_h$ for its
components. Under a local hypothesis on each $F_i$ (after setting aside some groups, the rest contracts to a doubled
cycle; \S\ref{r5-model-and-results}), $X$ is Hamiltonian if the support graph of the groups on the components is a
tree, or if $h\le3$ (computer-assisted), or if some spanning tree of the support carries two groups of a suitable
type on each edge.
\end{theorem}

Theorems~\ref{thm:links}--\ref{thm:transversal} each come with an infinite family of 5-connected line graphs to
which the theorem applies and which fails the minimum-degree condition of \cite{KV12}, the essential connectivity
conditions of \cite{KV22,GLY23} and 7-connectivity; Theorem~\ref{thm:alpha} extends \cite{KV12} to graphs with a few
independent degree-five vertices, and we give no family for it. The families for Theorems~\ref{thm:links} and~\ref{thm:skip} have $\alpha(X[D])$ linear in the order, those for
Theorems~\ref{thm:blocks}, \ref{thm:skip} and~\ref{thm:transversal} are 5-regular with roots of girth six or of
arbitrarily large girth, and the family for Theorem~\ref{thm:prejoined} has no links at all. Some families are Hamiltonian for simpler
reasons too (in \S\ref{r1-an-unbounded-example-for-b} the cycle of links is already a dominating closed
trail); the point of each is that the stated hypotheses hold where the earlier sufficient conditions fail.

\subsection{Methods and prior work}

All proofs produce an even representation and lift it to a dominating closed trail. For Theorems~\ref{thm:alpha},
\ref{thm:links}, \ref{thm:blocks}, \ref{thm:merge} and~\ref{thm:transversal} and Corollary~6.2 the representation
is connected on all points; Theorem~\ref{thm:prejoined} itself gives connectivity after identifying $C$; for Theorems~\ref{thm:skip} and~\ref{thm:colours} and Corollary~6.3 it is connected on
the points outside a skipped set $S$, and the trail dominates the edges at $S$ through the forced pairs. The
tools are classical and we credit them where they are used. Theorems~\ref{thm:alpha} and~\ref{thm:prejoined} rest on
the quasigraphs and skeletal partitions of Kaiser and Vr\'ana \cite{KV20}; the counting inequality (3.1) and the orientation argument of Theorem~\ref{thm:alpha} are those of
\cite[Section~8]{KV12} (with the two-erasure variant of its \S11 in the arXiv version), and the extra uncharged root
is used by Kaiser, Ryj\'a\v{c}ek and Vr\'ana \cite[Theorem~6]{KRV14}; what is new is that the charges landing on
parts of degree four give a matching in $G$ whose edges form an independent set in $X[D]$, which gives the numerical conditions of
Theorem~\ref{thm:alpha}; and Theorem~\ref{thm:prejoined} adds a protected clique on $C$ to the refinement
argument of \cite{KV20}. Theorems~\ref{thm:links}, \ref{thm:merge} and~\ref{thm:colours} use the matroid union
theorem for two matroids \cite{EF65,Sch03}. Theorem~\ref{thm:skip} selects a rainbow spanning tree by an $\mathbb F_2$-chain form of
the topological Hall theorem of Aharoni and Berger \cite{AB06}; the existence of rainbow spanning trees under a
partition condition goes back to Rado \cite{Rad42}, and the deletion and link recursion in its proof is the
hypergraph form of the deletion--contraction inequality of Berger and Guo \cite[Theorem~3.4]{BG25}; the
blocked-label count and the constant 14 are ours. For subdivided cubic cores the deletable sets of \S4 are the
nonseparating independent sets studied by Huang and Liu \cite{HL97}. In Theorem~\ref{thm:transversal} the local
tree-pairing property is a partition into pairs with no rainbow circuit, in the sense of B\'erczi and Schwarcz
\cite{BS20}, and its alternating two-matchings step is close to \cite[Theorem~5]{BS23}; the transversal setting and
the contact conditions are new. Theorem~\ref{thm:transversal} uses one tree for connectivity and
one for parity, the mechanism of Jaeger \cite{Jae79} and Catlin \cite{Cat88}.

We found none of the eight statements in the literature (search of 3 January 2027, listed in the data). The closest
results have different hypotheses: Ozeki and Zhang \cite{OZ26a,OZ26b} treat 3-connected claw-free graphs and line graphs
of 3-hypergraphs under conditions on domination number and minimum degree, and a preprint of Fang \cite{Fan26} treats covers of reduced
graphs in the 4-connected claw-free setting. The conjecture itself, even in the 5-connected case, remains open.

\subsection{Organisation}

Section~\ref{sec:prelim} sets up the reduction from $X$ to a hypergraph on the points, the cut bounds, and the
passage from representations to Hamilton cycles. Sections~\ref{sec:alpha}--\ref{sec:transversal} prove the theorems
in the order above, with the example families of Theorems~\ref{thm:links}--\ref{thm:transversal}. The text of Sections~\ref{sec:alpha}--\ref{sec:transversal}
keeps local notation; each section recalls what it uses. Section~\ref{sec:data} lists the code and data.

\section{Preliminaries}\label{sec:prelim}

\begin{lemma}\label{lem:cuts}
Let $X=L(G)$ be 5-connected with at least two points, and let $H$ be the hypergraph of links and triples on the points.
Every partition of the points into two nonempty sides is crossed by at least four labels of $H$, and by exactly four
only if one side is a single point of degree four. If $G$ is a simple $(4,3)$-biregular bipartite graph, then $X$ is
5-connected if and only if every partition of the points with at least two points on each side splits at least five
triples.
\end{lemma}

The proof is the reduction below; the biregular equivalence is the cut observation of \S\ref{r5-cut-observation}.

Use finite loopless roots, allowing parallel edges, and simple line graphs. Let \(X=L(G)\) be 5-connected. Call vertices of \(G\) of degree at least four points. Every edge has a point as endpoint, since otherwise it would have at most four neighbours in \(X\). In particular the other vertices are independent. With just one point the line graph is complete. For at least two points form a labelled hypergraph \(H\) as follows.

\begin{itemize}
\item
  Edges between points are links.
\item
  A nonpoint with two distinct neighbours supplies one link between them, even if one neighbour occurs twice.
\item
  A nonpoint with three distinct neighbours supplies their triple. Ignore nonpoints with at most one neighbour.
\end{itemize}

Every nontrivial point cut splits at least four labels. Indeed, place each nonpoint on the majority side of its neighbours with multiplicity, breaking ties arbitrarily. Exactly one root edge crosses per split label. A cut of size below five cannot have edges internal to both sides, since the crossing edges would separate \(X\). On an edgeless side a point sends all its at least four edges across.

Fix the point set even when up to two root edges are erased. Rebuild the labels with the same nonpoints. Each erasure drops a link, shortens a triple to a link, or does nothing. A representation uses a pair in a label or omits it. Its odd set consists of the points of odd degree in the resulting multigraph.

A connected representation with empty odd set lifts to a connected even subgraph of the remaining root by realizing each pair directly or through its own nonpoint. An Euler tour visits every point. Insert each other edge at one visit to a point endpoint, grouping all insertions at that visit. This gives a Hamilton cycle of the remaining line graph. For a Hamilton path with distinct specified ends \(f,g\) erase these root edges and choose point endpoints \(a,b\) respectively. Ask for odd set \(\{a\}\mathbin{\triangle}\{b\}\). Put an Euler trail from \(a\) to \(b\) between \(f\) and \(g\), starting a closed tour at \(a\) if necessary. The same insertion works, including the gaps at the two ends.

\textbf{Packing fact.} On one set \(E\) of labels suppose we have two graphical interpretations, permitting loops and parallel edges. We may use a disjoint union of graphs for the first interpretation. Disjoint spanning forests, one in each interpretation and spanning each of its components, exist precisely when, for every \(A\subseteq E\),
\[
 |E\setminus A|\ \ge\ [r_1(E)-r_1(A)]+[r_2(E)-r_2(A)]. \tag{2.1}
\]
This is the matroid union rank formula~\cite{EF65,Sch03} applied to the two graphic matroids. Indeed the maximum total size is the minimum of \(|E\setminus A|+r_1(A)+r_2(A)\), and equality to the sum of the two full ranks forces both bases. In a graph each rank loss is the increase in the number of components, counting isolated vertices.

\section{Few independent degree-five vertices, links, and blocks}\label{sec:alpha}

This section proves Theorems~\ref{thm:alpha}, \ref{thm:links} and~\ref{thm:blocks}. For a set $Z$ of at most two root
edges we write $H_Z$ for the hypergraph rebuilt after erasing $Z$, keeping the point set fixed.

\subsection{Parity and the skeletal count}\label{r1-parity-and-the-skeletal-count}

We use one external structural lemma. In the terminology of Kaiser and Vrána, \emph{Quasigraphs and skeletal partitions}, Corollary 7~\cite{KV20}, there is a representation by a forest and a partition \(\mathcal P\) such that

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  each part is connected by the forest inside that part and anticonnected there,
\item
  the complement of the quotient representation is acyclic in the hypergraph sense, i.e.~its incidence graph is a forest.
\end{enumerate}

An edge of the quotient is used just when its chosen pair crosses the partition. In particular a used original triple represented inside a part can become an unused quotient link. Anticonnectivity on a set means that for every nontrivial partition of that set some hyperedge meeting two of its parts is unused or has its chosen pair wholly inside one of those parts. This is the tight-complement condition on the set.

Here is the parity argument in full. Start with singleton clusters. Merge two clusters whenever an unused edge meets both, or a used triple has its chosen pair in one and its third point in the other. Anticonnectivity permits merging to a single cluster. Conversely any complete merger sequence rules out a violating partition by considering the first merge across it. We may thus merge inside each skeletal part first. If the unused quotient is connected, every one of its edges can be used for merging after this stage, so the whole set is anticonnected.

Suppose the original representation is a tree with such a merger sequence. Process its binary tree of merges from the top down. The parity difference between current degrees and the target sums to zero modulo two in the current cluster, initially by the evenness of \(W\). If the two children have odd differences, toggle one endpoint in each as follows.

\begin{itemize}
\item
  For an unused witness record a pair across the children in that edge. Include its effect in current degree parities. Multiple records for a single unused edge add by symmetric difference of endpoint sets. The final subset is even and has size at most three, hence is empty or a pair.
\item
  For a used witness with pair \(uv\) in one child and point \(w\) in the other, remove \(uv\) from the tree. If \(w\) lies on the \(u\) side, replace \(uv\) by \(wv\), and otherwise by \(uw\). This keeps a tree and toggles the required parities. A used triple can witness only one merge, since all its points then lie together. Its original pair is therefore still present when needed.
\end{itemize}

Subsequent steps affect only the children internally. At the leaves all target parities hold and the final tree guarantees connectivity. 

Suppose \(H_Z\) has no quasitree with tight complement. Apply the lemma. Put \(p=|\mathcal P|\) and \(m=|E(H_Z/\mathcal P)|\). Let \(t,u\) count the used and unused quotient triples respectively. The quotient forest uses at most \(p-1\) edges by contraction of connected parts. The unused quotient contributes at most \(p-1\) when links count once and triples twice, by counting vertices and edges in its incidence forest. If both are equalities the forest spans as a tree and the unused quotient is connected, contrary to the supposition. Consequently
\[
m+u\le 2p-3.
\]
Here \(p\ge2\). Let \(d_i\) be the \textbf{original} boundary of part \(i\) in \(H\) and \(z=|Z|\). Then
\[
4p+\sum_i(d_i-4)-2z\le 2m+t+u\le 4p-6+t-u,
\]
so
\[
t\ge 6-2z+u+\sum_i(d_i-4). \tag{3.1}
\]
This reproduces the count behind Kaiser and Vrána, Section 8~\cite{KV12} with the losses explicit. In particular \(p\ge3\) since \(z\le2\) and \(t\le p-1\).

\subsubsection{Proof of Theorem~\ref{thm:alpha}}\label{r1-proof-of-a}

Keep only the \(t\) forest edges representing quotient triples. Orient each tree away from a root. Each edge is charged to its head. At most \(\sum_i(d_i-4)\) charges land on parts of boundary at least five. Each other charged part is a singleton high vertex of original degree four. It is paired with the original degree-three centre of the charged triple. These root edges form a matching, since heads and triples are distinct, and each has line-graph degree five. Hence
\[
\alpha(X[D])\ge 6-2z.
\]
Moreover some charged point is needed. Root a component containing such a degree-four point at a degree-four point incident to a represented triple. The same bound on charges still holds and the root itself gets no charge. Thus at least \(7-2z\) degree-four vertices with degree-three neighbours are required. Taking the contrapositives for \(z=0,1,2\) proves Theorem~\ref{thm:alpha}.

We will also use the abstract consequence of (3.1) at \(z=0\). In any hypergraph with the cut bounds of Lemma~\ref{lem:cuts} and at most six points of degree four incident to triples, the same orientation argument gives a quasitree with tight complement. No root graph is needed for this consequence.

\subsection{Proof of Theorem~\ref{thm:links}}\label{r1-proof-of-b}

The idea is to reserve triples for parity. They can then connect three points at once. We also allow a triple already used to join two components to retain some flexibility for parity.

\subsubsection{A packing calculation}\label{r1-a-packing-calculation}

Let \(F\) have \(h\) components. Suppose we have a family \(R\) of sets of points that can be used for parity, in the sense that each independently permits adding the parity vector of any pair in the set or doing nothing. For now seek a spanning forest of \(F\) (a tree in each component) whose unused links together with \(R\) connect all points. For a partition \(P\) refining the component partition, let \(p=|P|\), let \(q\) be the number of classes after merging parts that meet a common set in \(R\), transitively, and let \(e_F(P)\) count crossing links. A necessary and sufficient condition is
\[
e_F(P)\ge p-h+q-1 \qquad\text{for every such } P. \tag{3.2}
\]

Indeed take the union of the graphic matroids on \(F\) and on the same links after identifying all points within each set in \(R\) (retain loops as matroid loops). We want disjoint independent sets of sizes \(|V|-h\) and \(r-1\), where \(r\) is the number of identified vertices. By the matroid union rank formula the maximum total size is the minimum over link subsets \(A\) of
\[
|E(F)\setminus A|+|V|-c(A)+r-c(A\cup R),
\]
where components count isolated points. Take \(P\) to be the components of \(A\). Adding all within-part links to \(A\) can only decrease this expression. This proves sufficiency, since \(c(A\cup R)=q\). Necessity follows also by counting how many links of the two forests must cross \(P\) and the merged partition respectively.

Once connectivity is secured separately, the available parity vectors span all even subsets. Indeed between any two points take a path using unused links and pairs within sets of \(R\) and sum its pair vectors modulo two. Every even subset is a sum of such endpoint pairs. We only use sets of size at most three, so sums within any single resource still give an allowed choice.

\subsubsection{The connected case with erasures}\label{r1-the-connected-case-with-erasures}

Apply (3.2) to the link graph \(F'\) of \(H_Z\), taking \(R\) to be all the remaining triples. This graph is connected since deleting at most two original links from a 3-edge-connected graph leaves it connected. For \(p\ge2\) let \(s\) count the merged classes consisting of one original part. Then \(2q\le p+s\).

Before erasures each of these \(s\) parts has hypergraph boundary at least four. Its remaining boundary consists entirely of links. Every other part starts with at least three crossing ordinary links. Consequently
\[
2e_{F'}(P)\ge 3p+s-2z\ge 2p+2q-4.
\]
For clarity on the mixed counting, a deleted original link costs at most one at each endpoint part. A shortened triple can decrease the boundary counted at the designated \(s\) parts by at most two in total and cannot destroy an original link elsewhere. These are all the possible losses. The inequality is (3.2) for \(h=1\), and \(p=1\) is automatic. Use the tree for connectivity and the remaining resources for parity. This proves the stronger assertion.

\subsubsection{Two or three components}\label{r1-two-or-three-components}

Here \(Z\) is empty. Choose \(h-1\) different triples with representative pairs forming a tree on the components of \(F\). Grow the tree one component at a time using a triple meeting the reached and unreached sides. If a previously used triple still meets both sides this greedy rule alone might reuse it. To see explicitly that a fresh one exists, every such cut has at least four crossing triples and at most one has already been taken.

Include all unchosen triples in \(R\). For each chosen triple meeting two components in a two-to-one split, put its same-component pair into \(R\). Indeed exchanging the endpoint on the double side toggles exactly that pair's parity and retains the edge of the component tree. For a chosen triple meeting three components keep the representative fixed. These switches preserve connectivity once each component has its spanning tree.

To check (3.2), let \(a\) components be split by \(P\), with a total of \(b\) parts in those components. Then \(p=b+h-a\). Every merged class contains a split-component part if \(a>0\). Otherwise a union of whole components separated from the rest would have boundary at most \(h-1<4\) because only the chosen triples could cross. If \(a=0\), the same cut argument gives \(q=1\) and (3.2) follows immediately.

For \(a>0\) each split-component part contributes at least three to the sum of crossing link degrees. For a merged class containing \(k\) such parts we would like at least \(2k+2\). This holds when \(k\ge2\) and can fail by only one when \(k=1\). A deficient class containing an unsplit component can be charged to that component, at most \(h-a\) times in total. Every other deficient class is a single part with three crossing links and thus at least one crossing triple, necessarily chosen. In any given split component a chosen triple can meet at most one such class, since if two of its points are in that component they are paired in \(R\). Thus the total deficiency is at most
\[
(h-a)+(h-1)a\le 2a+2
\]
for \(h\le3\) and \(a\ge1\). Summing gives \(2e_F(P)\ge2b+2q-2a-2\), exactly (3.2). The prescribed parity construction now applies, proving Theorem~\ref{thm:links}.

\subsubsection{An unbounded example for Theorem~\ref{thm:links}}\label{r1-an-unbounded-example-for-b}

On \(n=6m\) points, \(m\ge2\), take a cycle in cyclic order and the antipodal matching as ordinary links. Add a distinct degree-three centre on each triple \(\{i,i+n/3,i+2n/3\}\), \(0\le i<n/3\). All points have degree four. The link graph is 3-edge-connected. A cut crossing the cycle twice is a single interval and cannot be invariant under the antipodal shift, since the shorter shore contains no antipodal pair. Any nontrivial cut closed under the triples crosses the cycle at least six times by periodicity. A cut with at least four crossing cycle edges therefore has total hypergraph boundary at least five. An interval with both sides of size at least two has at least two crossing matching edges and at least one crossing triple. Singleton cuts have size four, and retaining a root edge on the singleton side would cost at least one more crossing edge, as in Lemma~\ref{lem:cuts}. Thus the line graph is 5-connected. Its degree-five vertices contain an independent set of size \(n/3\). The two edges from a triple centre to two of its points can be isolated together by deleting seven edges (the two points are nonadjacent), with adjacent edges remaining elsewhere. Thus the essential 8-connectivity hypothesis fails. (This example is Hamiltonian already because the cycle of links visits every point and so is a dominating closed trail; it shows only that the hypotheses of Theorem~\ref{thm:links} hold where the earlier sufficient conditions fail.)

\subsection{Proof of Theorem~\ref{thm:blocks} and the finite certificate}\label{r1-proof-of-c-and-finite-certificate}

A block of \(n\) points has \(t=(4n-5)/3\) internal triples. The internal degree of each point is at least two. Indeed deleting that point from the block leaves at least two points and at least two points outside the smaller set. For the latter assertion at least one point lies outside the original block because of the five external incidences. If the removed point has internal degree \(j\), the smaller set has boundary at most \(5-(4-j)+j=1+2j\) by counting external incidences and newly crossing internal triples. This is at least five. The internal triples also connect the block. Otherwise each internal component has at least three points and needs at least five external incidences, impossible.

For each proper subset \(S\) of the block with \(|S|\ge2\), the following upper bound on its boundary must therefore be at least five:
\[
4|S|-\sum_{e\text{ internal}} f(|e\cap S|),
\qquad (f(0),f(1),f(2),f(3))=(0,0,1,3). \tag{3.3}
\]
Indeed we count external incidences individually and count exactly one for each internal triple split by \(S\). Counting an external edge more than once can only increase the bound.

\textbf{Finite lemma.} For \(n=5,8,11\), every connected incidence graph with point degrees in \([2,4]\), \(t\) triples, and (3.3) at least five for all indicated subsets, with linearity imposed only for \(n=11\), admits a connected representation spanning the points for every even odd set.

Run \texttt{bash\ round1/verify.sh} with nauty~\cite{MP14} and a C++17 compiler. Output in \texttt{round1/verify.txt} is

\begin{verbatim}
5 5 missing=-1 count=3 missing=0 count=8
8 9 missing=-1 count=4655 missing=0 count=17910
11 13 missing=-1 count=11 missing=0 count=2792
\end{verbatim}

The columns are \(n,t\), followed by counts by number of missing parity sets, with \(-1\) denoting rejection by (3.3). This is a finite computation relying on nauty's bipartite enumeration. Specifically, \texttt{genbg\ -cq\ -d2:3\ -D4:3\ n\ t} generates connected simple bipartite graphs with the indicated degree bounds up to colour-preserving isomorphism. Distinct triple vertices can have identical neighbourhoods. For 11 points add \texttt{-Z1} to bound pairwise intersections. The verifier reads graph6, checks the triple sizes and tests (3.3) on all proper masks. For each survivor the recursion in \texttt{round1/verify.cpp} branches on all three pairs or omission of a triple. It maintains the component partition by reversible unions and the odd set by exclusive-or. A connected partial choice already realizes its parity by omitting the rest. A branch with fewer remaining triples than components minus one cannot connect. Early success requires \(2^{n-1}\) distinct masks, all necessarily even. An independent Python implementation in \texttt{round1/blocks.py} agreed on sizes 5 and 8. These checks are only for the stated sizes and filters.

Now contract every block, leaving uncovered points as singletons. Discard internal triples and replace crossing triples by their sets of distinct images, retaining multiplicities. A cut in the quotient has exactly the original boundary of its preimage. Every cut has size at least four, and if size four it must isolate an uncovered singleton on one side. When the quotient has at least three vertices, only uncovered points can have degree four. With two quotient vertices there are no triples, and with one the parity assertion is trivial. The proof of Theorem~\ref{thm:alpha} (the abstract consequence of (3.1)) thus supplies a connected representation for any prescribed even odd set in the quotient.

Given a desired even set in the original point set, prescribe oddness in the quotient according to its parity in each part. Lift every chosen quotient pair by picking an original point from each of its two parts in that triple. The remaining discrepancy in each block is even, and the finite lemma realizes it using only internal triples. These internal graphs connect the blocks and the lifted pairs connect their quotient. Taking the empty odd set proves Theorem~\ref{thm:blocks}.

\subsubsection{An infinite family for Theorem~\ref{thm:blocks}}\label{r1-an-infinite-family-for-c}

Here is a construction with no repeated point pair, so the incidence root has girth at least six. Use \(N=3m\) upper points, \(m\ge2\), in cyclic order. Take all consecutive triples and two copies of each triple \(\{i,i+m,i+2m\}\) for \(0\le i<m\). The upper hypergraph is 5-regular and 5-edge-connected. To see the cut bound, write a binary cyclic word for the two shores. With \(r\) transitions the number of crossing consecutive triples is \(r\) plus the number of runs of length at least two. Indeed the monochromatic triples within a run of length \(l\) number \(\max(0,l-2)\). For \(r\ge4\) the count is at least five since \(N\ge6\). For \(r=2\) the count is at least three, and the word cannot have period \(m\), so a spaced triple and its copy cross.

Replace each upper point by the following eleven-point block, with ports \(5,6,7,9,10\):

\begin{verbatim}
0 1 2     0 3 4     1 3 5     2 3 6     1 4 7
1 8 9     2 4 10    2 5 8     0 7 8     3 9 10
4 6 8     0 5 9     6 7 10
\end{verbatim}

Assign its five upper incidences bijectively to the ports in any order. The block has no repeated pair, as one can check from the list. Ports have internal degree three, all others four. Every internal cut costs at least three. In fact a smaller side of size \(k\le5\) containing at least two points has at least \(3k-\binom{k}{2}\) crossing triples, since every triple incident to two or three points on that side loses respectively one or three from the incidence count and each internal pair occurs at most once. This is at least five for \(2\le k\le5\). For any proper subset of size at least two, its internal boundary plus its number of ports is at least five, including when its complement is just one point. These block checks and the upper minimum cuts \(5,5,5\) for \(N=6,9,12\) are reproducible with \texttt{python3\ round1/examples.py}.

Every nontrivial cut with at least two points on each side of the expanded hypergraph costs at least five. Splitting two blocks already costs six. If just one block splits and all others are on the same side, use the preceding port bound on the opposite subset. If the other blocks occur on both sides, round the split block to the side with more ports. This changes at most two upper incidences, so at least three upper triples had crossed before rounding, in addition to the internal cut. If no block splits use the upper cut bound directly. The incidence graph therefore has 5-connected line graph by Lemma~\ref{lem:cuts}. Different external triples use disjoint ports, so the expanded hypergraph remains linear.

The line graph is 5-regular. Two incident root edges at a point have exactly six other root edges meeting their three endpoints, by \(4+3+3-4=6\). Removing these isolates a pair of adjacent line-graph vertices while leaving adjacent vertices elsewhere. Thus these examples fail the minimum-degree-six hypothesis of Kaiser and Vrána~\cite{KV12} and the essential connectivity hypotheses of Gu, Liu and Yu~\cite{GLY23} and Kaiser and Vrána~\cite{KV22}. They also have neither repeated pairs nor ordinary links. The proof does not use the Kabela--Ryjáček--Vrána Tutte-path equivalence~\cite{KRV26}.

\section{Skipping points and a rainbow spanning tree}\label{sec:skip}

Here $H$ is a 4-regular 3-uniform hypergraph with labelled, possibly repeated, triples; its incidence graph $R$ is
the root, and $L(R)$ is 5-regular. For a skipped set $S$ (at most one point in each triple), $F$ is the graph on
$U=V\setminus S$ of the kept pairs, isolates included, and $B$ is the set of remaining triples. The
\emph{relaxed test} asks that every component of $B$ has an even number of triples and that there are $h-1$ distinct
triples of $B$, where $h$ is the number of components of $F$, supplying pairs that form a tree on the components of $F$
and deletable from $B$ without changing its component partition on $U$.

\subsection{Why the relaxed test works}\label{r2-why-the-relaxed-test-works}

Start with \(F\) and the chosen tree pairs. Every component \(C\) of \(B\) has an even sum of degrees from \(F\), since this sum is \(4|C|-3|E(B[C])|\). Each tree pair contributes even total within one \(C\). Hence the current odd vertices in each \(C\) can be paired up and joined by paths of the remaining incidence graph within \(C\). Add those paths modulo two. Every remaining triple vertex has even degree, hence zero or two, supplying an allowed choice. The initial connected graph stays present since the new paths use fresh triples.

Lift the pairs to \(R\). This gives a connected even subgraph covering \(U\) and every triple vertex adjacent to \(S\). Thus every edge has an endpoint on an Euler tour of the subgraph. Insert the unused edges at visits to their covered endpoints, grouping each edge at one visit. The resulting cyclic ordering gives a Hamilton cycle of \(L(R)\). Here \(|U|\ge2\), since \(4|S|\le |E|=4|V|/3\).

\subsection{A sufficient condition with no bound on the number of components}\label{r2-a-sufficient-condition-with-no-bound-on-the-number-of-components}

\textbf{Theorem~\ref{thm:skip} restated.} Suppose \(H,S,U,F,B\) are as above. Assume that

\begin{itemize}
\item
  every point of \(U\) is in at least two triples of \(B\), and suppressing the degree-two points in the incidence graph \(D\) of \(B\) gives a 3-edge-connected multigraph \(G\),
\item
  for every partition of the components of \(F\) into \(p\ge2\) nonempty groups, at least \(14(p-1)\) triples of \(B\) meet at least two groups.
\end{itemize}

Then the relaxed test succeeds for this \(S\), and \(L(R)\) is Hamiltonian. In fact the partition bound can be replaced by \textbf{strictly more than} \(14(p-2)-6\) and at least one crossing triple for each such partition.

Suppression replaces a degree-two point and both its incidences by an edge between its two distinct triple vertices. Parallel edges are retained. The first hypothesis makes \(B\) connected and \(|B|=4|V|/3-4|S|\) is even. It remains to select the tree pairs. We give a self-contained proof using chains over \(\mathbb F_2\).

\subsubsection{Counting the triples whose deletion would cost connectivity}\label{r2-counting-the-triples-whose-deletion-would-cost-connectivity}

For \(A\subseteq B\), let \(c(A)\) count components of \(D-A\), deleting triple vertices but keeping every point. Call \(v\in B\setminus A\) blocked if \(c(A\cup\{v\})>c(A)\). The function \(c\) is nondecreasing and has increasing marginal increments. Indeed, the increment at \(v\) is the number of different components containing its three points after also deleting \(v\), minus one. Further deletions can only refine these components.

For \(A=\varnothing\) there are no blocked triples. A degree-three vertex of \(G\) cannot separate two components since each would need three edges to it. No suppressed point becomes isolated upon a single deletion.

For \(a=|A|>0\) we claim
\[
 \#\{\text{blocked triples}\}\le 9a-6c(A). \tag{4.1}
\]
Let \(i\) count edges of \(G\) internal to \(A\) and \(b\) count components of \(G-A\). Then \(c(A)=i+b\), as precisely those \(i\) suppressed points become isolated, and \(L=3a-2i\) edges leave \(A\). Delete the bridges of \(G-A\), leaving \(q\) pieces. The number of bridges was \(q-b\). Each piece is a proper nonempty set in \(G\) with boundary at least three. Thus
\[
 3q\le L+2(q-b),\qquad q\le L-2b.
\]
Every blocked triple is incident in \(G\) to a boundary edge to \(A\) or a bridge of \(G-A\). Indeed, away from \(A\) no suppressed point can become isolated by deleting that triple. If its deletion splits its current component, one resulting piece was joined to it by just one edge, since it has only three edges. That edge was a bridge. Consequently the blocked count is at most
\[
 L+2(q-b)\le 3L-6b=9a-6(i+b).
\]
This includes \(G-A\) empty. As a check, \texttt{round2/bridges.py} tests (4.1) by computing all \(c(A)\) directly when \(D\) subdivides every edge of a simple 3-edge-connected cubic graph. The columns are order, graphs, nonempty sets, minimum slack.

\begin{verbatim}
4   1      15  0
6   2     126  0
8   4    1020  0
10 14   14322  0
12 57  233415  0
\end{verbatim}

\subsubsection{A bound on holes in the complex of deletable choices}\label{r2-a-bound-on-holes-in-the-complex-of-deletable-choices}

Make a vertex for each possible pair of a triple of \(B\) joining different \(F\)-components, recording the triple as its label. Regard it also as an edge on the \(h\) components. Let \(K\) be the simplicial complex whose faces are sets of vertices with distinct labels such that deleting those labels leaves \(D\) connected. It is closed under taking subsets by monotonicity of \(c\).

Use augmented simplicial chains over \(\mathbb F_2\). A face of size \(r\) has dimension \(r-1\), the empty face generates degree \(-1\), and boundary sums over deletion of one element. Nonzero reduced homology in dimension \(j\) means there is a cycle there that is not a boundary. Degrees below \(-1\) are zero.

For any set of vertices \(X\), let \(W\) be its set of distinct labels. We claim that
\[
 \widetilde H_j(K[X])\ne0,\quad j\ge0
 \quad\Longrightarrow\quad |W|\le14(j+1)-6. \tag{4.2}
\]
In degree \(-1\), nonzero homology requires \(X\) empty, because all single vertices are allowed.

Here are details of the reduction used to prove (4.2). Describe a complex by a list of forbidden subsets, initially the minimal nonfaces of \(K[X]\). Discard duplicates and redundant supersets. If a forbidden set \(T\) has size \(r\ge2\), temporarily drop it and call the enlarged complex \(K'\). If homology is still nonzero in the current dimension, continue with \(K'\). Otherwise pass to the link of \(T\) in \(K'\), decreasing the dimension by \(r-1\). The link is on the remaining vertices, with each other prohibition \(P\) replaced by \(P\setminus T\). The link has nonzero reduced homology in the decreased dimension.

To see the last assertion, take a nonbounding \(j\)-cycle \(z\) in the old complex. In \(K'\) it bounds a chain \(y\). Split \(y\) into its terms containing \(T\) and the remaining terms. Deleting \(T\) from each term containing it gives a chain \(w\) of dimension \(j+1-r\) in the link. It is a cycle since \(\partial y\) has no terms containing \(T\). If \(w=\partial u\), add to \(y\) the boundary of the chain obtained by adjoining \(T\) to each term of \(u\). This cancels exactly the terms containing \(T\), making \(z\) bound in the old complex, a contradiction. This works also for \(w\) in dimension \(-1\).

The process terminates since the list shortens. At termination every remaining vertex is individually forbidden, for otherwise the complex is a simplex on at least one allowed vertex and every reduced cycle bounds by coning to that vertex. The final homology dimension is \(-1\). The sum of \(r-1\) over link steps therefore equals \(k=j+1\).

Let \(A\) be the labels of vertices removed at link steps, updated along the way. Each surviving prohibition is an original minimal nonface minus the vertices removed at link steps. The original prohibitions are pairs with identical labels or minimal sets of distinct labels whose deletion disconnects \(D\).

Call a link step full if it adds \(r\) new labels to \(A\). It then derives from a minimal disconnecting set. Its old, already removed portion is a proper subset of that set and has \(c=1\). Adding the remaining labels to this portion increases \(c\) by at least one. By increasing marginal increments, adding them to the current \(A\) also increases \(c\) by at least one. Every other step adds at most \(r-1\) labels. Thus with \(f\) full steps, at termination
\[
 1\le a=|A|\le k+f,\qquad c(A)\ge1+f,\qquad f\le k.
\]
Here \(k\ge1\), so some link step occurred. Each label outside \(A\) still has a vertex, now forbidden singly. This cannot derive from a repeated-label prohibition, since its other copy would have been removed. By the same marginal argument that label is blocked. Using (4.1),
\[
 |W|\le a+9a-6c(A)\le10k+4f-6\le14k-6,
\]
as claimed.

\subsubsection{Selecting a spanning tree}\label{r2-selecting-a-spanning-tree}

This step is a graphic form of the topological Hall principle of Aharoni and Berger (compare the homotopy version in~\cite{AB06}). The following chain proof supplies the precise version needed.

If \(h=1\), take no pairs. Otherwise, for each partition \(P\) of the \(h\) components into \(p\ge2\) parts, let \(X_P\) be the choices crossing \(P\). By (4.2) and the partition hypothesis, every reduced cycle in \(K[X_P]\) through dimension \(p-3\) bounds there. Indeed for \(j\le p-3\) with \(j\ge0\), a failure would give at most \(14(p-2)-6\) labels. Dimension \(-1\) uses nonemptiness.

Suppose no face of \(K\) connects the \(h\) components. Consider the complex \(Y\) of strict chains of partitions with at least two parts, ordered from finer to coarser. It is a cone since the discrete partition can be adjoined to every chain. Define an augmented chain map \(g\) from \(Y\) to \(K\) taking each flag \(P_0<\dots<P_t\) to a chain supported in \(K[X_{P_0}]\). Send the empty face to itself. Inductively the images of the facets sum to a cycle in this subcomplex, because a choice crossing a coarser partition also crosses a finer one. If \(P_0\) has \(p\) parts, then \(t\le p-2\), so the cycle has dimension \(t-1\le p-3\). Choose a filling as the image of the flag. This proves the chain-map assertion, including the augmentation at vertices.

In the reverse direction send a face \(\sigma\) of \(K\) of size \(m>0\) to the sum, over all orderings of its choices, of the flags of component partitions of the edge sets of the first \(1,2,\ldots,m\) choices on the \(h\) vertices. Ignore flags with repetitions. All partitions have at least two parts by supposition. This is an augmented chain map \(d\), again sending the empty face to itself. In fact a dependent edge set (one containing a cycle) contributes zero because some edge does not merge parts. For a forest the flags are strict. Deleting any nonfinal prefix cancels by swapping the two choices on either side of that step, and deleting the last prefix gives the images of the facets. For a dependent set, the only facets with nonzero possible images are forests. If any exist the original set has exactly one cycle. In the flags for each such forest, exchange its omitted cycle edge with the last cycle edge in the ordering. The two flags agree because all other cycle edges have appeared by that step, and the exchange is a fixed-point-free involution. This verifies the chain identity also for parallel edges.

Now \(dg\) on \(Y\) has zero diagonal in each nonnegative dimension. Indeed the first partition of any output flag is formed by merging the ends of one edge crossing \(P_0\). That partition cannot equal \(P_0\). In degree \(-1\) the trace is one. But on a finite augmented cone the sum of the traces of a chain endomorphism must be zero over \(\mathbb F_2\). To check this, let \(s\) adjoin the cone vertex, giving zero if present already. Then \(\partial s+s\partial=I\) including degree \(-1\). For the total endomorphism \(M=dg\), cyclic invariance of trace and \(M\partial=\partial M\) give
\[
 \operatorname{tr}M=\operatorname{tr}(M\partial s)+\operatorname{tr}(Ms\partial)=0.
\]
The contradiction gives a connecting face. Take a spanning tree within it. This is the required set of pairs and completes the proof.

\subsubsection{Extension to mixed root degrees}\label{r2-extension-to-mixed-root-degrees}

Let \(R\) be any simple root with 5-connected line graph. Every edge meets the set \(V\) of vertices of degree at least four, since otherwise its line-graph degree is at most four. Select \(S\subseteq V\) independent in \(R\) such that every neighbour outside \(V\) of a vertex in \(S\) has degree three and has just one neighbour in \(S\). Put \(U=V\setminus S\) and require \(|U|\ge2\).

Form \(F\) from the ordinary edges inside \(U\), a link for every degree-two vertex with both neighbours in \(U\), and a link joining the two \(U\)-neighbours of each degree-three vertex adjacent to \(S\). Form \(B\) from the neighbourhoods of the degree-three vertices with all neighbours in \(U\). If the two hypotheses of Theorem~\ref{thm:skip} hold for these \(F,B\), the line graph is Hamiltonian.

Indeed, the three preceding subsections only use the hypotheses on \(D,G\) and the partition counts, so select the same tree pairs. Keep all links of \(F\). The odd set of this graph together with the tree pairs has even cardinality, and \(D\) minus the chosen triples is connected. The path addition of \S\ref{r2-why-the-relaxed-test-works} therefore corrects all parities without needing any degree regularity. In fact it can realize any prescribed even odd set on \(U\) by correcting the symmetric difference. For the empty target, every edge with no endpoint in \(U\) joins \(S\) to a degree-three vertex used by a link, hence is dominated. The Euler tour insertion proves the assertion.

\subsection{Examples of unbounded girth and unbounded component count}\label{r2-examples-of-unbounded-girth-and-unbounded-component-count}

Here is a construction showing that the hypotheses can hold even in the absence of small dense configurations. Let \(G\) be a simple 3-edge-connected cubic graph. Its edges become the points of \(U\), and the three edges at each vertex form a triple of \(B\). Thus \(D\) is the subdivision of \(G\) and each point belongs to two triples of \(B\).

Arrange \(U\) in \(h\ge2\) disjoint cycles \(F\). Group the cycle edges in fours, adding a new point \(s\) to the ends of each edge in a group, using one \(s\) per group. The new points form \(S\). All points now have degree four. Assume that for every partition of the cycles into \(p\ge2\) groups at least \(14(p-1)\) vertices of \(G\) see edges in different groups. Theorem~\ref{thm:skip} applies. Here \(F\) has \(h\ge2\) components, so the skipped set alone does not connect the points.

\textbf{Line connectivity.} Consider any cut of the point set with at least two points on each side. If \(U\) is monochromatic, at least two points of \(S\) are opposite it and split eight or more triples. Otherwise colour the edges of \(G\) by their sides. If one colour occurs just once, the two endpoints give two split triples of \(B\). At least one \(s\) lies on the side of this single edge. All four triples at this \(s\) split since each contains two distinct points of \(U\) and only one point of \(U\) is on its side. Thus the cut costs at least six.

If both colours occur at least twice, at least three vertices of \(G\) are mixed. To verify this, deleting at most two vertices leaves \(G\) connected. Otherwise every remaining component needs at least three edges to the deleted set, so there must be exactly two deleted vertices, nonadjacent, and two components, each with three attachments. Placing each deleted vertex with the majority of its neighbours gives a cut of size at most two, impossible. If at most two vertices were mixed, all undeleted vertices would therefore have one common colour and at most one edge between the deleted vertices could have the other. This proves the assertion. If any cycle of \(F\) is split, two more triples split, giving five. If no cycle is split, apply the partition bound with \(p=2\). This proves 5-connectivity by Lemma~\ref{lem:cuts}.

\textbf{A concrete instance.} Run \texttt{python3\ -B\ round2/example.py} (NetworkX 3.7). Here \(G\) has two 24-cycles with respective steps 1 and 5 and a matching joining equal indices. There are four cycles of length 18 on \(U\). The script checks all partitions, searches for a valid tree, corrects parity, then checks the resulting cyclic ordering for exact edge coverage and adjacency, including wraparound. It also computes line connectivity independently. The output in \texttt{example.txt} is

\begin{verbatim}
min crossing by parts [(2, 24), (3, 38), (4, 45)]
tree triples and pairs {0: (14, 52), 3: (57, 5), 6: (68, 20)}
root 210 360 Euler tour 184 Hamilton cycle 360
girth 6 line connectivity 5
\end{verbatim}

The complete cycle in \texttt{round2/cycle.txt} also specifies the root. Each row gives a point (0--89) and a triple vertex (90--209), and these rows are all its edges.

\textbf{Realizing the parameters.} Fix \(h\ge2\) and any desired girth \(g\ge6\). We can take \(G\) as large as needed, of girth at least \(g\), with order divisible by \(8h\). Here are elementary details for existence.

Take the ball of radius \(g\) in the tree of reduced words on three involutions (words with no consecutive equal letters). Each letter acts by appending it and cancelling a repetition. Within the ball this pairs vertices along edges of its colour. Fix the unmatched vertices for that letter to obtain an involution. Every nonempty reduced word of length at most \(g\) moves the empty word, since none of its steps tries to leave the ball. Take these three permutations in direct product with three elements of a dihedral group of order \(8h t\), the first two chosen as reflections generating the group and the third the identity. Use the subgroup generated by the three paired elements and its undirected Cayley graph with those generators. It is simple cubic of girth greater than \(g\), and projects onto the dihedral group, so its order is a multiple of \(8h t\). Take \(t\) arbitrarily large.

For completeness, the graph is 3-edge-connected. In a connected simple cubic vertex-transitive graph choose a smallest shore \(A\) among all cuts of minimum size \(\lambda\). Its translates are disjoint or identical. For two overlapping distinct translates, boundary submodularity gives minimum cuts at the intersection and union (the union is proper since \(|A|\le |V(G)|/2\)), contradicting minimality. Any automorphism carrying one vertex of \(A\) to another must therefore preserve \(A\). Transitivity now gives the same external degree \(d\ge1\) at every point of \(A\), so \(\lambda=d|A|\). A value below three forces \(|A|\le2\), impossible in a simple cubic graph.

Partition \(E(G)\) into \(h\) equal classes, each of size divisible by four. To enforce the required crossing count, start with \(14(h-1)\) pairwise nonadjacent vertices of \(G\), available greedily for sufficiently large order. For each consecutive pair of classes along a path on the \(h\) classes, reserve 14 such vertices and put one incident edge into each of those two classes at every reserved vertex. These assignments are disjoint and consume at most 28 slots per class. Fill the remaining slots arbitrarily. At least \(p-1\) path edges cross any partition into \(p\) groups, giving the required count.

It remains to order each class into a cycle and group the cycle edges in fours while achieving girth \(g\) in the root \(R\). The following switching observation will be useful. In a simple graph of maximum degree four, suppose some edges are grouped into large sets, each joining two disjoint designated shores, and exchanges \(ab,cd\mapsto ad,cb\) within a set (\(a,c\) on the same shore) are permitted whenever the two edges are far apart. Suppose the fixed edges alone have girth at least \(l\). We can obtain girth at least \(l\) if every set has more than \(8(1+4+\cdots+4^l)\) edges. Indeed for a shortest cycle of length \(r<l\) take one variable edge \(ab\) on it, and another of its set with both ends at distance greater than \(l\) from both \(a,b\), possible by the degree bound. After the exchange no new cycle of length at most \(r\) arises. Using just one new edge requires a long cross path. Using both either requires long cross paths or requires old paths from \(a\) to \(b\) and \(c\) to \(d\) avoiding the removed edges, each of length at least \(r-1\). Thus the number of cycles of current shortest length decreases until that length increases. No loop or duplicate is created.

First make disjoint abstract cycles of slots, one per class. Subdivide each cycle edge by a triple vertex. Join these triple vertices to the points of \(S\) in groups of four, initially arbitrarily. Use the observation with \(l=2g\) and all these last incidences variable in one set. Exchanges preserve their required degrees. The fixed cycles have length at least \(2g\) for large enough \(t\). Next take the disjoint union with \(D\), and add a matching of the slots to the points of \(U\) in their classes. Use the observation again with \(l=2g\), varying the matching within each class. Both fixed graphs have girth at least \(2g\). Contract the matching to identify slots with their points. This is exactly the required incidence root. Any simple cycle of length \(r\) after contraction lifts to a cycle of length at most \(2r\) before contraction, since at each identified point at most one matching edge is needed. This gives girth at least \(g\).

The line graphs are 5-regular, excluding Kaiser and Vrána's minimum-degree-six theorem~\cite{KV12} and 7-connectivity. Two edges of \(R\) sharing a point form an adjacent pair in \(L(R)\) with exactly six external neighbours. Deleting these leaves the pair isolated and adjacent vertices elsewhere. This excludes the essential connectivity hypotheses of Gu, Liu and Yu~\cite{GLY23} and Kaiser and Vrána~\cite{KV22}. For large girth there are no repeated pairs, and for girth greater than 22 the blocks of Theorem~\ref{thm:blocks} are impossible. Indeed the incidence graph of a block of \(n=5,8,11\) points with \((4n-5)/3\) internal triples has more edges than a forest and a cycle uses at most \(n\) points. There are no ordinary links for Theorem~\ref{thm:links}, and a matching saturating all points exists since any \(k\) points have at least \(4k/3\) neighbours (or apply the usual augmenting-path proof of Hall's theorem). Thus Theorem~\ref{thm:alpha}'s independence bound also fails.

\section{Hierarchical mergers and two colours}\label{sec:merge}

\subsection{Hierarchical mergers}\label{r3-theorem-a}

Start with singleton groups of points. In any step take two or more current groups. On them put an edge for every label contained in their union meeting \textbf{exactly two} of these groups, between those two. Merge the groups if this multigraph is 3-edge-connected. Other groups are unchanged. Labels wholly within one child are never counted at that step.

\textbf{Theorem~\ref{thm:merge}.} If some sequence ends with a single group, then after any at most two root-edge erasures every even-cardinality odd set on the points has a connected representation. Thus \(X\) is Hamilton-connected and remains Hamiltonian after deleting any at most two vertices.

In particular first merge the individual components of the link graph if each is 3-edge-connected or a singleton. One more step suffices if the triples meeting exactly two components give a 3-edge-connected multigraph on them. Triples meeting three components are allowed. The result also applies to a deeper sequence with no such last step on the original components.

\textbf{Finding the groups.} There is a polynomial test for the existence of such a sequence. At the current partition build the graph of all labels meeting exactly two groups. A candidate set of groups has precisely its induced multigraph as merger graph. To find some admissible set, split the graph at any cut of size less than three and recurse on the two induced sides, discarding singletons. An admissible set cannot straddle such a cut. Stop at any nonsingleton graph with no such cut. Rebuild the graph after a merger, since a triple may now meet just two groups.

Any admissible merger is safe for this test. Given a successful sequence, perform the proposed merger first and then simulate each old step on the distinct current groups containing its children. The current partition coarsens the old one throughout. Skip a step with only one image. Otherwise the old node graph after identifying equal images is still 3-edge-connected, since every new cut lifts to an old cut. Every nonloop edge of this identified graph remains available, because its label still meets exactly the two indicated groups. This proves the simulation and hence the test. There are at most the number of points minus one mergers and ordinary minimum cuts suffice.

\subsubsection{The two graphs}\label{r3-the-two-graphs}

Record the sequence as a rooted tree with point leaves. At each internal node \(v\) the graph \(D_v\) on the children uses the labels of that merger. Each label belongs to at most one such graph, since the lowest node containing all its points is unique. A triple meeting three children at this node is set aside.

For a link in \(D_v\) use the obvious point pair. For a triple \(xyz\) with \(x,y\) in one child and \(z\) in the other, assign the nominal pair \(xz\) and make the pair \(xy\) freely available for parity. Either choice of \(x,y\) as the nominal endpoint works. A set-aside triple supplies all its pairs for parity only.

After erasures keep a shortened label in its original \(D_v\) if it still meets the two children there, now as a link. Otherwise remove it from that graph and give any surviving pair to parity only. Set-aside labels stay for parity only. Each node graph loses at most two edges and is connected. Write \(E\) for all surviving node-graph labels and \(R\) for the graph of free parity pairs, including all point vertices.

The first interpretation of \(E\) is the disjoint union of the surviving node graphs. The second uses nominal pairs after contracting the components of \(R\). It is connected because the node graphs are connected and lifting a tree in each connects the leaves by induction up the hierarchy. We want a first basis for connectivity and a disjoint second basis for parity.

\subsubsection{The count}\label{r3-the-count}

Fix \(A\subseteq E\). In each node graph use only \(A\) and let \(p_v\) be the number of components. Call \(v\) split if \(p_v>1\). Write
\[
 g=\#\{v:p_v>1\},\quad d=\sum_v(p_v-1),\quad m=|E\setminus A|.
\]
Let \(Q\) be the partition of the points into the \(q\) components of \(R\) plus the nominal pairs of \(A\). The target in (2.1) is \(m\ge d+q-1\). When \(q=1\), \(m\ge d\) by the first graph alone. Assume \(q\ge2\).

Each of the \(p_v\) components at a split node defines a part, the union of the point sets of its children in that component. Count parts at different nodes separately. A part is pure if it lies in a single class of \(Q\). Let \(k_i\) count the pure parts in class \(i\).

If \(g>0\), at most \(g-1\) parts are impure. Indeed a child subtree with no split node is connected on its leaves by the nominal pairs of \(A\), by induction. A part made entirely of such children is pure because the children are joined by \(A\) in that node graph. Hence each impure part contains a split descendant, and can be assigned one nearest such descendant with no intervening split node. These assignments are distinct, since the nearest strict split ancestor is unique and its parts are disjoint. At least one highest split node is unassigned. Therefore
\[
 \sum_i k_i\ge \sum_{v\text{ split}}p_v-(g-1)=d+1. \tag{5.1}
\]

Let \(b_i\) count nominal endpoints in class \(i\) of labels of \(E\setminus A\), counting both ends even for an internal pair. Thus \(\sum b_i=2m\). With no erasures,
\[
 b_i\ge4,\qquad b_i\ge3k_i. \tag{5.2}
\]
For the first inequality, every original label crossing the class boundary has to be in \(E\setminus A\) with its nominal pair crossing. A set-aside triple lies in a single class, and a double side \(xy\) of a node triple also lies in a single class by \(R\). For the second inequality each pure part has at least three edges leaving its component in the original node graph. Each supplies one endpoint in the class. Different nodes use disjoint labels, and two parts charging the same edge at one node charge opposite ends.

With \(z\le2\) erasures, there are nonnegative losses \(l_i\) with \(\sum l_i\le2z\) such that \textbf{both} inequalities hold with \(b_i+l_i\) in place of \(b_i\). Here are details to avoid paying twice for one erasure. Use the actual post-erasure parts and \(Q\) throughout, but the original cuts for the two lower bounds.

\begin{itemize}
\item
  A lost original link costs one unit at each endpoint class. A triple entirely lost costs at most one unit per original point, covered by at least two erasures.
\item
  A shortened node triple still in the node graph loses no part-boundary contribution. For the class-boundary count a triple shortened to a pair loses at most two class incidences. If the pair is internal to a class and the deleted point was outside, pay one to each of these two classes. If the pair crosses, only a possible third class can be lost. The same class-boundary accounting applies to a shortened set-aside triple, which never contributes to part boundaries.
\item
  If the singleton side \(z'\) of a node triple \(xyz'\) is deleted, \(xy\) is in \(R\). Pay one to the common class of \(x,y\) and one to the class of \(z'\), whether distinct or equal. These payments cover the missing ends of the node edge for pure parts and also every lost class-boundary incidence of this label.
\end{itemize}

Each payment is usable in the two separate estimates. This proves the simultaneous claim.

For each integer \(k\ge0\), \(\max(4,3k)\ge 2k+2\). If \(g>0\), (5.1) now gives
\[
 2m+2z\ge 2\sum_i k_i+2q\ge2d+2+2q,
\]
which proves (2.1) since \(z\le2\). If \(g=0\) then \(d=0\) and \(2m+2z\ge4q\) suffices. This finishes the count.

\subsubsection{Realization}\label{r3-realization}

Keep the nominal pairs of the first basis. The second basis together with \(R\) connects the points. To change the present odd set to the requested one, pair the points in the symmetric difference and add paths between paired points in this connected graph, modulo two. Each traversed edge toggles its endpoints. Within a label combine toggles by symmetric difference of point sets. An even subset of at most three points is empty or a pair. In a first-basis triple only the double-side toggle is available, so the nominal connection either stays or changes to the other cross pair. Every chosen node tree therefore still connects its children. This proves Theorem~\ref{thm:merge}.

\subsubsection{A limit on the method}\label{r3-a-limit-on-the-method}

On nine points take a 9-cycle of links and two copies of each triple \(\{i,i+3,i+6\}\) for \(i=0,1,2\). The line graph of the root realizing triples by stars has connectivity five (also checked in the script). Indeed a nontrivial point cut costs the cycle transitions plus twice the number of split residue classes. With no split class the transitions number at least six. With exactly one split class and at least two points per shore, two transitions would require an interval with both sides of size at least two to split only one class, impossible by looking at the shorter interval of length two through four. Singleton cuts cost four and retaining a root edge there increases the cost. Indeed, in this example the only way to retain an edge there is to put a triple centre with the singleton against its majority.

If the cycle alone is used as a one-level node graph, every spanning tree leaves just one link, insufficient to join the three free parity components. Thus replacing 3 by 2 can break this packing. The cycle itself gives Hamiltonicity.

\subsection{An infinite family for Theorem~\ref{thm:merge}}\label{r3-an-infinite-family-for-a}

In the examples below the root has point degree four, ordinary point edges and triple centres only. To verify 5-connectivity it suffices that every cut with at least two points per shore splits at least five labels. Indeed a root cut separating two edge-containing sides must have points on both sides. If there is only one point on one side, the majority assignment costs four and puts all triple centres on the other side. Keeping an internal edge on the singleton side puts at least one incident centre there, increasing the cost by at least one. Conversely, if deleting at most four root edges disconnects the line graph, the resulting root has two edge-containing components and hence admits such a cut.

Take \(h=3^D\) blocks, \(D\ge1\), indexed from \(0\) to \(h-1\). Each is a 14-vertex simple cubic 3-edge-connected graph. For specificity, replace one vertex of the Petersen graph by \(K_{2,3}\), attaching its three former neighbours bijectively to the degree-two vertices. This is 3-edge-connected. To see the replacement rule, splice two simple cubic 3-edge-connected graphs at deleted vertices by matching their three neighbours. A nontrivial split of either remainder has at least two internal crossing edges, by putting the deleted vertex on a majority side. Splitting both thus costs at least four. If just one splits, contract the other remainder to recover a cut of the corresponding original graph. Separating whole remainders costs three. Here the second graph is \(K_{3,3}\). For the Petersen graph, the smaller shore has at most five vertices and girth five gives at most a forest or a 5-cycle on that shore, proving the cut bound. The choice avoids a spanning even subgraph inside an individual block, since a Hamilton cycle would have to use two splice edges and give one in Petersen.

Use each point once as a port in a triple. The hierarchy above the blocks consists of residue classes modulo \(3^j\) at level \(j\), with the root at level zero and individual blocks at level \(D\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  For every cyclically consecutive pair \(i,i+1\) use two triples. Each takes a port from each of these two blocks. The third ports are from \(i+3\) and \(i+4\), respectively, modulo \(h\). Use distinct ports throughout, including when \(h=3\). This takes six ports per block by translation symmetry, and all these labels meet exactly two root children.
\item
  Work upwards at every internal node strictly below the root and above the individual blocks. On its three children use five triples with multiplicities \(2,2,1\) on the three pairs. Double one end of each as desired. Each child has at least eight unused ports when needed and spends at most eight here. Indeed a subtree of \(L\) blocks has \(8L-15(L-1)/2=(L+15)/2\) ports after its internal construction, by counting its \((L-1)/2\) ternary mergers.
\item
  The three root children now have equal numbers of unused ports. Put them in triples one from each child.
\end{enumerate}

The internal node graphs have minimum cut three or more, including at the root by the consecutive-block edges. This proves the grouping hypothesis. For the point cuts, splitting at least two blocks costs at least six. With just one split block and other blocks on both sides, the path of other blocks in cyclic order adds at least two to the internal three. If all other blocks are together, consider the subset of the split block opposite them. For two points the internal cut costs at least four by simplicity and at least one triple crosses. For three or more points the internal cut costs at least three and at least two triples cross, since no triple uses three ports of one block. If no block splits, the doubled cyclic edges give at least four. For a cut with just four of these edges, some other triple must cross. Indeed if any nonroot ternary merger is split into whole children of different sides, one of its five triples crosses. Taking a lowest mixed node gives such a merger unless the three root children are monochromatic, in which case the last step gives crossing triples. This verifies the cut test.

Here the ordinary link graph has \(h\) components. The degree-five vertices of the line graph form disjoint triangles, one per triple, and have independence number \(14h/3\). Thus Theorems~\ref{thm:alpha} and~\ref{thm:links} do not apply for \(D\ge2\). Moreover, for \(D\ge2\) every triple crossing the three root children (meeting at least two of them) uses three distinct original blocks. So on the original link components the graph from triples meeting exactly two components is disconnected. The intermediate mergers therefore really add cases. The residual minimum-degree hypothesis of Theorem~\ref{thm:skip} cannot hold since each point is in only one triple. Theorems~\ref{thm:blocks}, \ref{thm:colours} and~\ref{thm:transversal} need a \((4,3)\)-biregular bipartite root, which this is not.

\subsection{Two colours and a specified skip}\label{r3-theorem-b-and-a-test-for-a-specified-skip}

Let a simple \((4,3)\)-biregular root be given by points of degree four and labelled triples. Choose \(S\) of points meeting each triple at most once. On \(U=V\setminus S\), keep the opposite pair of every triple meeting \(S\), forming \(F\) with isolates included. Call its components colours. Write \(B\) for the remaining triples. Here \(|U|\ge2\) since \(4|S|\le4|V|/3\).

For this criterion one may discard any triples in \(B\). Among those retained require that each meets at most two colours. Form \(R\) by connecting all three points in each monochromatic triple and the two same-colour points in each bichromatic triple. Its components, called pieces, lie within colours. Make one edge per bichromatic triple between its pieces (there are exactly two). Call this multigraph \(J\). Identify all pieces of each colour to obtain \(K\), retaining edge labels.

\textbf{Theorem~\ref{thm:colours}.} Suppose there are at least two colours. A sufficient condition for a dominating closed trail avoiding \(S\) and visiting all of \(U\) is
\[
 J\text{ is 3-edge-connected and }K\text{ is 4-edge-connected}.
\]
In fact the sufficient condition can be replaced by the following exact test for the two-tree construction. For every partition \(P\) of the colours into \(p\) nonempty groups, if \(M\) is the set of \(K\)-edges crossing it, require
\[
 |M|-c(J-M)+1\ge p-1, \tag{5.3}
\]
where \(c\) counts components including isolates. For this version require \(J,K\) connected. The proof works for any connected \(J\) when there is just one colour, by the same parity argument.

\textbf{Proof.} We seek edge-disjoint trees spanning \(K\) and \(J\) respectively. In (2.1), for \(A\) a set of edge labels, put \(p=c(K[A])\), \(q=c(J[A])\), using spanning subgraphs. The requirement is \(m=|E\setminus A|\ge p+q-2\). For the partition into \(K[A]\) components, \(M\subseteq E\setminus A\). Adding one edge to \(M\) increases \(c(J-M)\) by at most one. Thus (5.3) implies the requirement. Conversely take \(A=E\setminus M\) for an arbitrary partition, since \(K[A]\) then has at least \(p\) components.

To see why the two connectivity bounds work, each component of \(J[A]\) maps into a component of \(K[A]\). If \(p=1\) the count follows from connectivity of \(J\). Otherwise let \(s\) count components of \(K[A]\) containing just one component of \(J[A]\). Each such single component is the entire preimage and has boundary at least four by the bound on \(K\). The others in \(J[A]\) have boundary at least three by the bound on \(J\). Since \(2p\le q+s\),
\[
 2m\ge 3q+s\ge 2q+2p.
\]
This proves the packing.

Keep \(F\) unchanged. For the tree on colours, use a cross pair in each of its triples. The tree on pieces, realized by nominal cross pairs, together with \(R\) gives a connected parity graph on \(U\). Correct the odd set to empty exactly as in Theorem~\ref{thm:merge}. Changing the double endpoint in a colour-tree triple preserves that tree. Thus connectivity and evenness hold together. After lifting, every edge with no endpoint in \(U\) goes from \(S\) to a centre used by a forced pair of \(F\). All edges are dominated, and Euler insertion proves Hamiltonicity.

There is also an exact interpretation for the retained two-colour system. With each piece \(C\) prescribe parity \(\sum_{x\in C}d_F(x)\pmod2\). We need a subset of edges of \(J\) of the prescribed parities whose images connect \(K\). Necessity follows by summing degrees within each piece. Conversely use cross pairs of this subset and correct within each piece using \(R\). All such changes preserve the subset of transitions. In particular when \(F\) is even this asks for an even subgraph of \(J\) connecting the colours. Condition (5.3) is sufficient for this goal, with no claim of necessity for the parity goal.

\subsection{Examples and an obstruction for Theorem~\ref{thm:colours}}\label{r3-examples-and-an-obstruction-for-b}

Start with a simple 3-edge-connected cubic graph \(J_0\), whose vertices are assigned colours with adjacent vertices of different colours. Replace each vertex by a triangle, matching the three old incident edges to distinct triangle vertices. Call the new cubic graph \(G_0\). These are splices with \(K_4\), so 3-edge-connectivity persists. Colour each internal edge by its old vertex and each intertriangle edge by one of its endpoint colours. One may further expand a triangle vertex to a triangle of the same colour, keeping old edge colours.

Let \(U=E(G_0)\) and put in \(B\) the three edges at each vertex of \(G_0\). Make each colour class on \(U\) into a cycle, forming \(F\). Assume all classes have size at least four and \(4\) divides \(|U|\). Group the edges of \(F\) in fours and for each group add a new point of \(S\), extending each edge of the group to a triple with that point. For each consecutive pair of colours in cyclic order first give them a common group with two edges from each, then group any leftovers arbitrarily. We use at least three colours. The point degrees are four.

The pieces are precisely the expanded vertices of \(J_0\), including intertriangle edges assigned to them. Indeed all internal edges of an expanded vertex connect via shared endpoints in \(R\), and an assigned external edge joins them at its own end. The opposite end supplies a bichromatic triple. Thus \(J=J_0\) and \(K\) is its colour identification.

\textbf{Line connectivity.} Consider a point cut with at least two points per shore. If \(U\) stays together, at least two points of \(S\) are opposite and split at least eight triples. If one edge of \(G_0\) is alone on its side among \(U\), its endpoints give two split triples of \(B\). At least one point of \(S\) is on that side, splitting all four of its triples since every opposite pair consists of distinct points.

Otherwise each side has at least two edges of \(G_0\). At least three vertices of \(G_0\) see edges from both sides. Indeed a simple cubic 3-edge-connected graph stays connected after deleting at most two vertices. If deletion disconnects, each remaining component needs at least three edges to the deleted vertices. Thus exactly two nonadjacent vertices were deleted, with two components each having three attachments. Placing each deleted vertex with the majority of its neighbours gives a cut of size at most two, impossible. Hence if at most two vertices were mixed, after their deletion all remaining vertices would see the same side, leaving at most one edge on the other side. This proves the bound of three. Splitting a cycle of \(F\) now adds at least two. If no cycle splits, at least two consecutive colour pairs straddle the cut, each adding at least two split triples from its common group. This proves 5-connectivity by Lemma~\ref{lem:cuts}.

\textbf{Positive family.} For \(h\ge8\) divisible by four take the prism with two \(h\)-cycles and identity rungs. Its edge connectivity is three, since splitting both cycles costs four, splitting just one costs at least two cycle edges and a rung, and separating whole cycles costs \(h\). Give top vertex \(i\) colour \(i\), bottom vertex \(i\) colour \(i+2\) modulo \(h\). Assign each cycle edge to its tail in a cyclic orientation and each rung to the top endpoint. Each colour has nine edges after triangle expansion and \(|U|=9h\). The graph \(K\) has two copies of the colour cycle and the edges of step two, hence is at least 4-edge-connected. Theorem~\ref{thm:colours} applies. For this same \(S\), the \(3h\) crossing triples for the discrete partition fall below even the weaker Theorem~\ref{thm:skip} count \(>14(h-2)-6\). We have not excluded all other choices of \(S\) for Theorem~\ref{thm:skip}.

\textbf{Negative example.} Use Petersen with all ten colours different. Orient its outer and inner 5-cycles cyclically and assign their edges to the tail, assigning the remaining edges arbitrarily to an endpoint. Expand all vertices as above and expand one new vertex once more. Thus \(|U|=45+3=48\), every class has size at least four, and \(|S|=12\). Now \(K=J\) is Petersen. As \(F\) is even, the exact interpretation of Theorem~\ref{thm:colours} requires a connected spanning even subgraph of Petersen. This would be a Hamilton cycle by cubicity. To recall why none exists, the number of spokes used must be two or four. Two would force their indices adjacent on both the outer and inner cycles, whose steps are one and two modulo five. With four, rotate the omitted spoke to index zero. On each rim both edges incident with zero are forced, and the two remaining vertices must be paired. With outer vertices \(a_i\), inner \(b_i\), this already closes the 5-cycle \(a_0 a_1 b_1 b_4 a_4 a_0\). This proves impossibility.

In fact \textbf{no dominating closed trail can avoid this specified \(S\)}, even without requiring it to visit all of \(U\). Every triple meeting \(S\) must have its centre visited to dominate the skipped incidence. Its only two usable edges are the forced pair, and these pairs already cover \(U\). Thus 3 in place of 4 for \(K\) fails for the specified-skip conclusion. It does not rule out another choice of \(S\), or Hamiltonicity.

\textbf{Repair for the concrete negative example.} Here is a choice of the cycle orders and common groups giving an explicit solution once some skipped points are allowed back. In each colour put the original three internal triangle edges first in the cycle order, followed by its other points. The extra expansion retains those three old edge labels, with endpoints updated. For each colour use the two length-two paths centred on positions zero and two (positions numbered from zero) for its two common groups, one path for each group. The paths are edge-disjoint even on a 4-cycle. This uses precisely the four required edges per colour.

For a path \(a,b,c\) assigned to the common group of point \(s\), replace \(ab,bc\) by \(as,sc\) in their respective triples. Do this on both cycles sharing that group. The resulting graph on the nonmiddle points and the ten common-group points is even and connected. Indeed after suppressing each passage through a common-group point separately we recover each cycle with two middle positions bypassed, possibly a digon, and the common groups join cyclically consecutive colours. Now in \(G_0\) take all the internal triangles, using a 5-cycle through the three original triangle edges at the extra expansion. The 5-cycle goes around the expanded corner by a two-edge detour in the new triangle. Translate each such cycle to pairs of successive edges at its vertices, using the corresponding triples of \(B\). Each cycle covers both lost middle points and meets the connected graph at least at the third original triangle edge. The result is connected and even. All points of \(U\) are visited and the remaining skipped incidences are dominated as before. The file \texttt{round3/petersen-order.txt} gives the resulting Hamilton cycle.

\section{A pre-joined set of points}\label{sec:prejoined}

\subsection{The partition theorem}\label{r4-the-partition-theorem}

Let \(H\) be a finite hypergraph with labelled edges of size two or three (links and triples). A representation chooses at most one pair from each label. Its graph has all points as vertices and one edge for each chosen pair. Multiplicities count. Write \(d_H(B)\) for the number of labels meeting \(B\) and its complement.

\textbf{Theorem~\ref{thm:prejoined}.} Fix a nonempty set \(C\) of points. For every partition \(\mathcal P\) into at least two nonempty parts let \(r\) count the parts meeting \(C\) and \(a\) those disjoint from \(C\). Assume

\[
 \sum_{B\in\mathcal P}d_H(B)\ \ge\ 2r+5a-3. \tag{6.1}
\]

For every even-cardinality set \(W\) of points there is a representation with odd set exactly \(W\) whose graph becomes connected upon identifying \(C\).

In particular, it suffices that every cut splitting \(C\) have size at least two and every nonempty set disjoint from \(C\) have boundary at least five. Indeed, if \(r=1\) the other parts alone pay \(5a\). When \(r\ge2\) all parts meeting \(C\) split it. We will also use (6.1) directly with many degree-four points outside \(C\).

The additive constant cannot be decreased uniformly for arbitrary \(H\). Testing \(-4\) instead of \(-3\) gave the small example \(C=\{0,1\}\), with third point \(2\) and three copies of the link \(02\). A two-part partition isolating \(1\) has sum zero, meeting the weakened bound zero. Other bipartitions have sum six and the discrete partition has sum six against the weakened bound five. No real representation can make \(1\) odd. This is a limitation for arbitrary prescribed parity with possibly disconnected \(H\), and says nothing against the original conjecture.

\subsubsection{Auxiliary clique}\label{r4-auxiliary-clique}

Add a separately labelled virtual link between each pair of points of \(C\). Require every virtual link to be used. They model connectivity only. All other labels are real. For a representation \(\pi\) write \(\pi(e)\) for its pair or the empty set.

Say \(X\) is connected if the induced pair graph on \(X\) is connected. Say it is \textbf{anticonnected} if every nontrivial partition of \(X\) has some label meeting at least two parts with its chosen set contained in one part (the empty set is allowed). A label may also meet points outside \(X\). A used link cannot witness anticonnectivity. Call a partition solid if its parts are connected and anticonnected.

For a partition \(\mathcal Q\), form the quotient by retaining just the labels meeting several parts and replacing their points by the distinct parts they meet. A label is represented in the quotient if its chosen pair crosses parts. The other quotient labels form the complement. A cycle in this complement means a cycle in its incidence graph, equivalently a cyclic list of distinct parts with distinct labels joining successive parts, allowing two parts and two labels.

\textbf{Lemma 6.1.} With all virtual links kept used, there is a representation and a solid partition \(\mathcal Q\) with acyclic quotient complement and at most \(a\) real represented quotient labels, where \(a\) counts parts disjoint from \(C\).

The proof in \S\ref{r4-proof-of-lemma-2} also shows that at equality the quotient pair graph, including the virtual links, is connected. First see why this suffices. Put \(p=r+a=|\mathcal Q|\). If \(p=1\) we already have connectivity and anticonnectivity on the full set. Otherwise let \(b\) be the number of represented real quotient labels, \(t\) the number among these of size three, \(l\) the number of complement links and \(u\) the number of complement triples. There are no virtual labels in the complement. Its incidence forest gives \(l+2u\le p-1\) by counting edges and vertices. If \(b=a\) and \(l+2u=p-1\), the complement is connected. The represented quotient is also connected, as proved by the local count at the end of \S\ref{r4-proof-of-lemma-2} (the forest after identification is then a tree). Together with solidity this gives connectivity and anticonnectivity on all points. Indeed a partition splitting a solid part has a witness there. In a partition keeping all parts whole, a crossing complement label has empty pair or pair inside one part.

In every other case \(b+l+2u\le a+p-2\). Hence

\[
 \sum_{B\in\mathcal Q} d_H(B)
 =2b+t+2l+3u
 \le 2(a+p-2)+a-u
 \le 2r+5a-4,
\]

contrary to (6.1).

\subsubsection{Realizing parity}\label{r4-realizing-parity}

Take a spanning tree of the connected pair graph, including a tree on \(C\) of virtual links. This is possible by extending that virtual tree. Omit all other real pairs and discard the surplus virtual links. Anticonnectivity persists, since a used virtual link was never a witness and removing a real pair can only make the label more available.

Starting at singletons, merge two current groups whenever a label meets both and its pair is empty or contained in one of the two. Such a choice exists by anticonnectivity until there is one group. No virtual label is needed. Traverse this binary tree of mergers in reverse, with a discrepancy set given by current \textbf{real} odd vertices symmetric-differenced with \(W\). Its size in the current group is even. If both children have odd discrepancy, toggle one point of each by using the recorded witness.

\begin{itemize}
\item
  For an originally unused label, record a pair across the two children, updating the discrepancy immediately. Multiple uses of the label are combined by symmetric difference. An even subset of at most three points is empty or a pair.
\item
  For a used triple with pair \(uv\) in one child and third point \(w\) in the other, remove \(uv\) from the current tree. If \(w\) is on the \(u\) side, insert \(wv\), otherwise insert \(uw\). This preserves a tree and toggles the required two parities. A used witness can occur at only one merge since all three of its points are together thereafter. Its original pair is still in the tree at its turn.
\end{itemize}

The tree for this procedure ignores all recorded additions on originally unused labels. Later changes stay within children. At singleton groups every discrepancy vanishes. Removing the remaining virtual links leaves connectivity after identifying \(C\). This proves Theorem~\ref{thm:prejoined} subject to Lemma 6.1.

\subsection{Proof of Lemma 6.1}\label{r4-proof-of-lemma-2}

We spell out the refinement argument, adapted from the skeletal lemma proof~\cite{KV20}, to specify exactly where the virtual links are protected. We do not assume the represented graph is a forest.

\subsubsection{Refinement and choice of representation}\label{r4-refinement-and-choice-of-representation}

In a set \(X\), maximal anticonnected subsets partition \(X\). Indeed overlapping anticonnected sets have anticonnected union, since a nontrivial partition of their union must split at least one. Also, two disjoint anticonnected sets have anticonnected union whenever a label meets both with its chosen set contained in one of them. Call the maximal sets anticomponents. They can be computed by merging from singletons with this rule, using only witnesses whose chosen set lies in one of the two merging groups. At termination no anticonnected subset spanning groups is possible, by applying its definition to the partition it inherits. These observations also apply with one label deleted.

Fix a representation including the virtual clique. Starting with one part, refine alternately by components of the induced pair graph, then by anticomponents, in each current part. Record each step, including those making no change. After two consecutive unchanged steps the partition \(P\) is solid. We call these ordinary steps. At such a stable point inspect the quotient complement.

For any cycle in it, look at the first refinement step at which some consecutive two members of the cycle were separated. This is well-defined because all cycle vertices are distinct current parts. All lie in one parent \(X\) just before that step. Each cycle label joining two members separated at that step is called leading for this cycle. This definition includes the special refinements below.

A leading label \(f\) is called removable at \(P\) under either of the following conditions.

\begin{itemize}
\item
  It is unused and deleting the label leaves every part anticonnected.
\item
  It is used, with pair inside one part, and dropping that pair leaves every part connected.
\end{itemize}

If the complement is acyclic or some leading label of some cycle is removable, end the process. Otherwise take the first leading label of any cycle in a fixed total ordering of labels (the least in their union). Make a special refinement.

\begin{itemize}
\item
  If \(f\) is unused, refine by anticomponents with the entire label \(f\) deleted.
\item
  If \(f\) is used, refine by components after dropping its pair.
\end{itemize}

This changes the partition since \(f\) is not removable. The change is only for that step, and the next round of ordinary steps starts with components using the full representation again. A special step affects just one parent. Indeed \(f\) crosses \(P\), so at most one part contains two points of \(f\). In the unused case those two points are separated by the special step. Otherwise adding back \(f\) could not join distinct anticomponents. In the used case the pair is a bridge in the induced graph of its parent. In particular the process is finite.

Compare records at their first difference. For an ordinary step prefer fewer resulting parts. At an inspection prefer ending to continuing, and in the continuing case record the decisive label, then the special refinement, preferring fewer parts. Break any ties between different labels or different partitions of the same size in a fixed way. The two possible reasons for ending have identical records. Choose a maximal record and, among its realizations, one with fewest used real labels. Only representations keeping all virtual links used compete. Write \(Q\) for the final solid partition.

\subsubsection{Two changes that improve the record}\label{r4-two-changes-that-improve-the-record}

Suppose a step first splits points \(u,v\) of a real label \(e\), within parent \(X\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  If \(e\) is used as \(uv\) and the endpoints have an alternative path in the induced pair graph on \(X\) avoiding this edge, dropping the pair improves the record.
\item
  If \(e\) is unused, adding \(uv\) improves the record provided \(X\) is anticonnected after the addition. For the very first component step there is no such proviso.
\end{enumerate}

Here are the comparisons. Until the indicated split, the pair is inside one current part. Dropping it preserves connectivity wherever the alternative path is present and can only enlarge anticomponents. Adding it can only enlarge components. It preserves anticonnectivity on any previously anticonnected superset of \(X\) if \(X\) stays anticonnected. Indeed a partition splitting \(X\) has a witness there, and one keeping \(X\) together loses no witness. On earlier parts disjoint from \(X\) the label meets at most one point. Thus at earlier ordinary steps either an improvement has occurred or the partitions coincide. In this comparison an earlier resulting part containing the two points contains all of \(X\).

At any earlier inspection with identical history, the quotient complement and the list of leading labels are unchanged because \(uv\) is internal. If the modified process ends there it improves the record. Otherwise the same decisive label \(f\) is used. For the special step, \(f\ne e\). In fact, a decisive used \(e\) would be a bridge despite the alternative path. A decisive unused \(e\) with \(u,v\) together would separate them at this special step, contrary to its being earlier. For the component refinement deleting \(f\), an alternative path needed for dropping \(uv\) still lies in \(X\), since the bridge \(f\) has its ends in different resulting parts. For the anticomponent refinement deleting \(f\), the addition test on \(X\) is still valid since \(f\) meets \(X\) in at most one point. Thus the same preservation arguments work at special steps too. This proves the comparisons up to the first split.

At that split the following checks give strict improvement if there has been no earlier difference.

\begin{itemize}
\item
  Dropping \(uv\) cannot be at an ordinary component split. At an anticomponent split its now unused label joins the two anticomponents containing \(u,v\). If the split is special, the decisive label cannot be the dropped label, by the alternative path. A special bridge deletion of another edge could not have separated the ends of a present edge. In the special anticomponent case, the coarser partition after dropping \(uv\) is an improvement if the process still continues with the same decisive label. Ending at the inspection also improves it.
\item
  Adding \(uv\) across an ordinary component split joins components. No anticomponent split could have separated \(u,v\) while \(e\) was unused and available. If a special anticomponent split deleted \(e\) itself, \(e\) has just two points in \(X\). After adding \(uv\), this label cannot witness any partition of \(X\) that it crosses. Thus anticonnectivity after the addition would contradict the special split. Finally, if the split deleted the pair of a used decisive label \(f\), the addition joins the two sides of that bridge. The leading \(f\) becomes removable, so the process ends at that inspection, an improvement.
\end{itemize}

For a special split these comparisons again use the identical quotient complement just before it. This proves both tests. We will also use the non-strict form of the dropping test for \(u,v\) in the same \textbf{final} part with an alternative path there. All earlier comparisons still apply. If the final inspection had a removable used leading label equal to \(e\), it remains removable as an unused label. Indeed \(e\) crosses \(Q\) and has just \(u,v\) in their part, so as a used label it was never needed for anticonnectivity within any part. Thus in this case the process still ends there, and the tie-break on the number of used real labels rules out the drop's being possible.

\subsubsection{The final complement}\label{r4-the-final-complement}

If it has a cycle then there is a cycle with a removable leading label \(e\). No virtual link belongs to the quotient complement. A used removable \(e\) contradicts the final-part dropping test just proved. Suppose then that \(e\) is unused. Let \(Q_1,Q_2\) be the consecutive parts it joins and choose \(u,v\) in them from \(e\). Let \(X\) be the parent at the first split of these parts. All the parts of the cycle lie within \(X\).

With \(e\) deleted, all these parts are anticonnected. Their union stays anticonnected by following the other labels around the cycle as a path. For each of those labels its pair is empty or is contained in one of the two parts it joins, since it has size at most three and is in the quotient complement. Thus after adding \(uv\) in \(e\) there is still an anticonnected subset of \(X\) containing \(u,v\).

Except possibly at the very first component split (the first step), \(X\) was anticonnected before the addition. Indeed an ordinary anticomponent split is impossible with \(e\) unused, a special step starts from a solid partition, and an ordinary component step follows an anticomponent step or a special step. After a special anticomponent step the parts are anticonnected even without its deleted label. Immediately after a special component step no component split occurs. Consequently, whenever the addition proviso applies, \(X\) stays anticonnected. A partition separating \(u,v\) has a witness in the anticonnected subset just found, and a partition keeping them together loses none. The addition test now contradicts maximality. This proves acyclicity of the final complement.

\subsubsection{Counting without deleting virtual links}\label{r4-counting-without-deleting-virtual-links}

On the final parts draw just the real represented quotient edges and identify all parts meeting \(C\). The resulting multigraph is a forest, loops included as forbidden cycles. Indeed, a cycle avoiding the identified vertex lifts to a real cycle of final parts. A simple cycle using it lifts to a real path with both ends meeting \(C\), possibly a closed path or a single edge. Take the earliest step separating the ends of any \textbf{real edge} on the lifted cycle or path. Immediately before that step all its parts lie in a single parent \(X\), by consecutiveness. Each final part is connected. In the path case the endpoints can be joined inside \(X\) by a virtual link between their points of \(C\) if they are distinct. Thus a real edge first separated at that step has an alternative walk between its ends inside \(X\), contrary to the dropping test.

There are \(a+1\) vertices after identification. Hence \(b\le a\), with equality exactly when the represented quotient including virtual links is connected. This completes Lemma 6.1.

\subsection{Mixed roots}\label{r4-mixed-roots}

All roots are finite and loopless. Parallel root edges are allowed. Let \(L(G)\) be 5-connected, so it has at least six vertices. Let the points be the vertices of \(G\) of degree at least four. Every root edge meets a point since otherwise it meets at most four other edges. Ignore isolates. If there is only one point the line graph is complete. Make the following labelled hypergraph \(H\).

\begin{itemize}
\item
  Retain edges between points as ordinary links.
\item
  At each nonpoint with two or three distinct neighbours take their set as one link or triple. Ignore nonpoints with only one neighbour.
\end{itemize}

A crossing label costs one crossing root edge when placing each nonpoint on the majority side of its neighbours counted with multiplicity, breaking ties arbitrarily. This minimizes the root cut for that point partition. If the cut has size at most four, one shore has no internal edge, or the crossing edges separate the line graph. On an edgeless shore all the edges incident with the points there cross, so this shore contains exactly one point of degree four and the cut has size four.

\textbf{Corollary 6.2.} Suppose a connected graph \(T\) of links of \(H\) has vertex set \(C\) containing every point of degree four in \(G\). Assume that in \(H-E(T)\) every cut splitting \(C\) costs at least two. Then \(L(G)\) is Hamiltonian. In fact every even prescribed odd set on the points can be realized by a connected spanning representation of \(H\).

For \(|C|\ge2\), any nonempty set disjoint from \(C\) has boundary at least five by the preceding cut argument. No label of \(T\) crosses it. Apply Theorem~\ref{thm:prejoined} to the remaining labels, prescribing the symmetric difference of the target with the odd set of \(T\), then add \(T\). If \(|C|=1\), the only possible deficient disjoint part is the entire complement of \(C\), of boundary at least four. Even here (6.1) holds since \(r=1\) and the deficit is at most one.

To see Hamiltonicity, take empty odd set and lift each chosen pair to its edge or to a two-edge path through its own nonpoint. A connected even subgraph with at least one edge has an Euler tour. Here it covers every point. Insert each unused root edge at a visit to a covered endpoint, grouping the insertions assigned to a visit. This gives a cyclic order of all root edges, successive ones sharing endpoints, as required. This proves directly the direction of the Harary--Nash-Williams criterion~\cite{HNW65} we use. Neither Ryjáček's closure~\cite{Ryj97} nor the Tutte-path reformulation~\cite{KRV26} is needed.

The same proof permits some degree-four points outside \(C\) whenever (6.1) holds after deleting \(T\). For instance, with \(|C|\ge2\) at most three uncovered degree-four points are harmless if every cut splitting \(C\) still costs at least two and when \(r=1\) the part meeting \(C\) has remaining boundary at least two (or check (6.1) separately for \(r=1\)).

\subsection{A criterion without original links}\label{r4-a-criterion-without-original-links}

Let \(G\) be a simple \((4,3)\)-biregular bipartite graph, with point set \(V\) the degree-four side and labelled triples from the degree-three side. The line graph is 5-regular. As in Corollary 6.2, if a point cut with at least two points per shore has fewer than five crossing triples the majority placement yields a line-graph cut of size at most four. Conversely a separation into two edge-containing sides requires points on both sides. With a single point on one side the minimum cut costs four, and retaining an edge there costs at least one extra since every incident triple has two points opposite. This proves the cut test of Lemma~\ref{lem:cuts}.

Choose \(S\subseteq V\) meeting each triple at most once. At every triple meeting \(S\) force the pair outside \(S\). Suppose the resulting graph \(F\) on \(U=V\setminus S\) consists of a connected graph on \(A\) with at least one edge and isolated points \(D=U\setminus A\). Write \(B\) for the untouched triples.

Within \(A\), join two points whenever they occur together in any triple of \(B\). Take the components of this graph, including singletons, as \textbf{pieces}. Form \(J\) on the pieces and the individual points of \(D\) by replacing each triple in \(B\) by its distinct images, discarding one-element images. Keep labels. Write \(C\) for the set of pieces.

\textbf{Corollary 6.3.} If \(J,C\) satisfy (6.1), the line graph is Hamiltonian. One concrete sufficient set of conditions, assuming 5-connectivity, is

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  every cut of \(J\) separating pieces has size at least six, and
\item
  every point of \(D\) belongs to at least three triples of \(B\) meeting \(A\).
\end{enumerate}

Here the first condition means that at least one piece is on each side. Nothing requires a triple to be confined to two components of \(F\).

\textbf{Proof of the sufficient conditions.} In a partition as in (6.1), let \(k\) count singleton parts disjoint from \(C\). Their boundary is four each since no point of \(D\) meets a forced label. Every other part disjoint from \(C\) has boundary at least five by the point cut test, since the opposite side includes \(A\) of size at least two. The sum \(M\) of boundaries of parts meeting \(C\) is at least \(3k/2\). Indeed, each of the \(k\) points supplies at least three incidences with labels meeting \(C\), each such label accounts for at most two of these incidences, and it crosses a part meeting \(C\). When \(r\ge2\) we also have \(M\ge6r\), giving
\[
 M\ge \tfrac13(6r)+\tfrac23(3k/2)=2r+k.
\]
When \(r=1\), \(M\ge k\) is already enough. Adding \(5a-k\) proves (6.1).

\textbf{Lifting.} Ask Theorem~\ref{thm:prejoined} for the odd set specifying, at each piece or individual point, the sum of its original \(F\)-degrees modulo two. The total is even. Lift each selected pair to arbitrary representatives in its original triple. Together with \(F\) this connects \(U\), since \(F\) connects all of \(A\). We need to correct the individual parities inside each piece.

A triple wholly in \(A\) was discarded and can supply any pair or nothing. A triple with two points \(x,y\) in \(A\) and one in \(D\) can always toggle \(x,y\). If its link in \(J\) was used, exchange \(x\) and \(y\) as endpoint. If unused, insert \(xy\). Such changes preserve connectivity after identifying \(A\), hence also with \(F\) present. These available pairs generate all even subsets in each piece by adding paths between paired odd points. Combine all toggles within one triple by symmetric difference as in the proof of Theorem~\ref{thm:prejoined}. This gives a connected even graph covering \(U\). All triple centres incident with \(S\) are used. Thus after lifting to \(G\) every edge has a visited endpoint, and Euler insertion proves the corollary.

This argument can also prescribe any even odd set on \(U\) by including its contributions in the request and the final corrections. For a fixed \(S\) the two sufficient conditions are checkable by incidence counts and minimum cuts. To evaluate the latter replace each triple by a triangle with edge weights \(1/2\) and each link by an edge of weight one. Every cut has exactly its former weight. Test cuts separating a fixed piece from every other piece.

\subsection{An infinite family with three distinct components at every surviving triple}\label{r4-an-infinite-family-with-three-distinct-components-at-every-surviving-triple}

Take an even integer \(b\ge4\), and index blocks by \(i\) modulo \(b\). There are \(18b\) points of \(A\), denoted \(c(i,j)\) with \(0\le j<18\), ordered by index \(i+bj\) (using \(0\le i<b\)). Make \(F\) a cycle in this order. Group the cycle edges in fours according to the starting index modulo \(18b/4\). For each group add one point of \(S\) and extend its four edges to triples by this point. The four edges are disjoint.

The following are all the untouched triples \(B\).

\begin{itemize}
\item
  For each \(i\), take nine triples
  \[
   \{c(i,j),c(i,(j+1)\bmod 9),c(i,9+j)\},\qquad 0\le j<9 .
  \]
  Call the last nine points ports. Each block is now one piece.
\item
  For each \(i\) take six points of \(D\), denoted \(x(i,0),\ldots,x(i,5)\). Use the first three as one triple, the last three as another. Between these two sets take all edges of a \(K_{3,3}\), extending each to a triple. For \(t,j\in\{0,1,2\}\) take
  \[
   \{x(i,j),x(i,3+((j+t)\bmod3)),c(i+t,9+3t+j)\}.
  \]
\end{itemize}

The port assignments are bijective. Every point has degree four. A point in the first nine of a block has two internal and two forced incidences, a port has one internal, two forced and one with \(D\), and each point of \(D\) has one within its shore and three across. No pair repeats. In particular, consecutive points of \(F\) belong to different blocks, each port is used once outside its own block among the untouched triples, and the two shores have no internal pair among the edges of the \(K_{3,3}\).

\textbf{The criterion.} Each point of \(D\) has exactly three incidences meeting \(A\). In a cut of \(J\) splitting \(C\), at least two cyclic indices \(i\) have pieces \(i\) and \(i+1\) on opposite sides. For each such \(i\) the six points \(x(i,j)\) have incident triples with pieces on both sides, so each forces at least one crossing triple. Each crossing triple pays at most twice. This gives at least six, as required.

\textbf{Line connectivity.} Consider a cut with at least two points on both sides.

If \(A\) stays together, each opposite point of \(S\) contributes four crossing triples. One opposite point of \(D\) contributes at least three more if present. Two opposite points of \(D\) alone already force at least five triples with ports since their three incidences each overlap at most once. These bounds cover the case.

If \(A\) splits, every transition around \(F\) forces a crossing triple. With four transitions or more, at least one untouched triple crosses, because the untouched hypergraph is connected. Indeed the nine internal triples connect each block, and the \(K_{3,3}\) triples connect each six-point group to its three consecutive blocks.

With just two transitions, take the shorter interval of \(A\) on one side, of length \(1\le l\le9b\). No block is wholly in this interval since an interval containing all 18 positions of a block needs at least \(17b+1\) positions. For \(l\ge3\) the interval meets at least three blocks, each contributing an internal crossing triple. For \(l=2\) it meets two blocks, each contributing at least one. If these contribute only one each, the two points are ports. At least one triple with a port and two points of \(D\) must cross. Otherwise each \(K_{3,3}\) forces its six points and all nine assigned ports to have the same side, impossible with just two ports in the interval.

For \(l=1\) an internal triple crosses. If any point of \(D\) is on this interval's side, at least two of its three triples with ports cross since all three ports are distinct. Otherwise at least one point of \(S\) must be on this side. At most one of its four disjoint edges of \(F\) touches the interval, so it contributes at least three additional crossings beyond the transitions. This proves the bound of five throughout. Thus the line graph is 5-connected, with connectivity exactly five by regularity.

The example is a special arrangement for checking the criterion. In particular its matchings admit a separate simple tour, used as a computational check. The general proof of Corollary 6.3 imposes none of these block or matching arrangements.

\textbf{Comparison.} The examples fail the minimum degree hypothesis of Kaiser and Vrána~\cite{KV12}. Two incident root edges at one point have six other edges meeting their three endpoints. Removing those six isolates an adjacent pair of line-graph vertices while another adjacent pair survives elsewhere. Thus the examples also fail the essential connectivity hypotheses of Gu, Liu and Yu~\cite{GLY23} and Kaiser and Vrána~\cite{KV22}, as well as Zhan's 7-connectivity condition~\cite{Zha91}.

There are no ordinary links to start Theorem~\ref{thm:merge}. The degree-five vertices of the line graph have an independent set of size at least \(6b\) by choosing at each \(x(i,j)\) its incidence with the \(t=0\) matching if \(j<3\) and with the \(t=1\) matching otherwise. This exceeds the bound of Theorem~\ref{thm:alpha}. For the displayed \(S\), \(F\) has \(h=6b+1\) components and there are only \(20b\) untouched triples in total. This fails even the weaker bound of Theorem~\ref{thm:skip} \(>14(h-2)-6\) at the discrete partition. Every surviving label of \(J\) meets three components of \(F\), so the two-colour retention of Theorem~\ref{thm:colours} leaves no connection to \(D\). We have not excluded different choices of \(S\) or every other sufficient condition in the literature.

\subsubsection{Reproduction}\label{r4-reproduction}

Run in the folder \texttt{round4/} with Python 3.10+, NetworkX and nauty's \texttt{genbg} on the path.

\begin{verbatim}
python3 -B colour.py
python3 -B corecheck.py
python3 -B family.py
\end{verbatim}

The text outputs are in the corresponding .txt files. The final script gives

\begin{verbatim}
b 4 points 114 triples 152 tour 264 order 456 kappa 5
b 6 points 171 triples 228 tour 396 order 684 kappa skip
b 10 points 285 triples 380 tour 660 order 1140 kappa skip
b 20 points 570 triples 760 tour 1320 order 2280 kappa skip
\end{verbatim}

The script checks degrees, pair multiplicities, connectivity and evenness of the lifted tour, exact coverage of root edges by the Hamilton order and all cyclic intersections. It computes line connectivity directly only for \(b=4\). For this smallest case the order is in \texttt{cycle4.txt}, one root edge per row with the point first. For the independent tour check take all forced pairs, the port and left endpoint for \(t=0\), port and right endpoint for \(t=1\), and both \(D\) endpoints for \(t=2\). This gives degree two at every point of \(D\) and six port contributions per block. Use the nine internal triples sequentially to clear parity at each port and carry any remaining discrepancy around the block. The sum is even, so the last step closes. Every point of \(D\) was joined directly to \(A\) already.

\section{An exact transversal}\label{sec:transversal}

\subsection{Model and results}\label{r5-model-and-results}

Let \(R\) be a finite simple bipartite graph with degrees four on one side (the \textbf{points}) and three on the other. Each degree-three vertex gives a labelled triple of points. Assume \(L(R)\) is 5-connected. Suppose a set \(S\) of points meets each triple exactly once. On the remaining points \(U\) form the loopless 4-regular multigraph \(F\) by replacing each triple \(sxy\) by the edge \(xy\), keeping its label. The four edges with a given \(s\) form a \textbf{group}. Write \(F_i\) for the components, indexed by \(1,\ldots,h\). A group contacts the indices of its four edges, with multiplicity. The \textbf{support graph} on the indices joins different indices appearing in the same group.

Here is one version of the local hypothesis.

\begin{itemize}
\item
  In each \(F_i\) one may put aside whole groups confined to that component. Colour two edges of each such group red and two blue. The red graph and blue graph on \(V(F_i)\) must have the same connected components, called blocks. This includes isolated vertices. Contract these blocks and discard the put-aside edges. Require the remaining multigraph \(D_i\) to be a \textbf{doubled cycle} on \(b_i\ge 2\) blocks, with no loops. For two blocks this means four parallel edges. One can put aside nothing, in which case the blocks are singletons.
\end{itemize}

\textbf{Theorem~\ref{thm:transversal}.} Under this local hypothesis, \(L(R)\) is Hamiltonian if any of the following holds.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  The support graph is a tree, of arbitrary order.
\item
  \(h\le 3\), with arbitrary contacts. The three-component case uses the finite check in \S\ref{r5-three-components-finite-proof}.
\item
  There is a rooted spanning tree of the support graph with the following contacts on each parent-child edge. There are either two groups of type \(2+2\) on those indices or two groups with one edge in the child and three in the parent. All other contacts are unrestricted, including groups on four distinct indices.
\end{enumerate}

In fact there is a connected even representation on \textbf{all} points, choosing at most one pair from each triple. More generally, the representation can have any prescribed even-cardinality odd set \(W\subseteq U\) while still visiting all points. For \(h=1\) Hamiltonicity alone holds even without the local hypothesis, by using all the \(F\) edges and omitting \(S\).

The local hypothesis can be weakened. It suffices for \(D_i\) to have \(2b_i\) edges on \(b_i\) blocks and, after deleting \textbf{any two} edges, to admit a partition into pairs such that taking either member of each pair always gives a spanning tree. Only this last property and the edge count are used. For a doubled cycle, if the deletions occur in one parallel pair, use all the other parallel pairs. If in different pairs, pair the two surviving singles and keep the intact pairs. In both cases each transversal omits just one position of the original cycle. This also works for two blocks.

For the given \(S\), if \(h>1\) no dominating closed trail can avoid \(S\). Indeed each edge from \(s\) to a triple vertex must then be dominated at the triple vertex. The trail would have to use exactly the other two incidences at every triple, giving all the disconnected components of \(F\). The proof brings every point of \(S\) back into the trail.

\subsubsection{Cut observation}\label{r5-cut-observation}

For a point cut with at least two points on each side, at least five triples split. Otherwise place each triple vertex with the majority of its neighbours. At most four root edges cross and each side contains an edge, since an edgeless side would send at least eight incidences across. This would disconnect the line graph by at most four vertex deletions.

Conversely this split-triple bound suffices for 5-connectivity here. If deletion of at most four root edges leaves two edge-containing components, partition the root into two shores along components with surviving edges on both sides. Both contain points. A shore with just one point already costs four split triples. Keeping a surviving edge there puts at least one triple vertex on the minority side, costing at least one more crossing. The other cases follow from the bound. The graph orders here exceed five.

For a cut of the component indices, place every \(s\) on the side of the majority of its four \(F\) edges, breaking ties arbitrarily. Both sides have at least two points. Consequently
\[
 \sum_{s\in S}\min(a_s,4-a_s)\ge 6, \tag{7.1}
\]
where \(a_s\) counts its edges on one side. Indeed this is the split-triple count and has the parity of \(\sum a_s\), which is even by 4-regularity. Put-aside groups contribute zero.

\subsection{A local conjecture that fails}\label{r5-computation-and-conjectures}

We first tried to use every triple as a pair incident with \(s\). Each \(F\) edge then points to the chosen endpoint. In a spanning even solution every point of \(U\) must have indegree exactly two, by summing indegrees. The incoming pairs define a matching \(Q\) on edge labels in each component. A strong local conjecture was that for any prescribed perfect matching \(P\) on those labels, some such orientation makes \(P\cup Q\) one alternating circuit. The matching models how a tour might return through the rest of the graph.

We tested connected loopless 4-regular multigraphs up to isomorphism using nauty's~\cite{MP14} \texttt{geng} and \texttt{multig}. For each, \texttt{round5/test.cpp} branches over the two heads of each labelled edge, pruning indegrees exceeding two. At full depth all indegrees are two. It pairs the incoming labels and tries every perfect matching \(P\) recursively by pairing the first free label. The orbit length of label zero under \(P Q\) must be the order of the graph, since on an alternating circuit of length \(2j\) it is \(j\). Matchings are counted on labelled edges, without factoring out automorphisms. The graph counts agree with OEIS A129417~\cite{OEIS}.

\begin{verbatim}
order   graphs   failing graphs     matchings    failing matchings
 2         1          0                    3             0
 3         1          0                   15             0
 4         3          1                  315             1
 5         6          2                 5670             6
 6        19         12               197505           254
 7        50         36              6756750          3923
 8       204        182            413513100        157158
\end{verbatim}

The smallest failure has labels in order \(01,01,02,03,12,13,23,23\) and zero-based partners \(1,0,5,4,3,2,7,6\). This refutes the prescribed-matching conjecture only. The earlier exploratory Python version is in \texttt{round5/local.py}.

\textbf{Revised conjecture.} For any exact transversal with 4-edge-connected components \(F_i\) and 5-connected line graph, a connected even representation exists visiting every point and using two or four incidences at each \(s\). We prove the stated subclasses. The crucial change is to use some labels as ordinary \(xy\) edges and to reserve separate trees for connectivity and parity.

\subsection{A selection lemma}\label{r5-a-selection-lemma}

Call a label \textbf{active} when its triple \(sxy\) is to use \(sx\) or \(sy\). An inactive label may use \(xy\) or nothing. On put-aside groups activate the two blue edges. On the remaining groups we seek the following.

\begin{itemize}
\item
  Two or four active labels per group, and an even total in each \(D_i\).
\item
  The indices are connected by joining all indices with active labels in the same group.
\item
  In each \(D_i\) there are two edge-disjoint spanning trees, a red tree using only inactive labels, and a blue tree allowed either kind.
\end{itemize}

These suffice. Expand the trees by using spanning trees inside every block of the respective colour. In each \(F_i\) keep the red tree as ordinary edges. For each active label choose either endpoint and use its edge to \(s\). The graph on the points is connected by the second condition, and each \(s\) has positive even degree. In \(F_i\) the number of currently odd points is even by the first condition, since the red edges contribute even total degree. Pair these odd points and toggle the edges on the blue tree paths joining the pairs, modulo two. An inactive blue label toggles between no pair and \(xy\), and an active blue label switches between \(sx\) and \(sy\). Both toggle exactly \(x,y\). All red trees and all component contacts persist. This proves connectedness and evenness.

Lift pairs to their two-edge paths through the corresponding triple vertices. Take an Euler tour. Every remaining root edge has a point endpoint on the tour. Insert it at a visit to that point, grouping insertions at a common visit. The cyclic order uses every edge exactly once with consecutive edges incident, so gives a Hamilton cycle of \(L(R)\).

\subsubsection{Simultaneous choice of the two trees and the active labels}\label{r5-simultaneous-choice-of-the-two-trees-and-the-active-labels}

In the following rules put-aside labels no longer participate. Some labels are prescribed active, others prescribed inactive, and the remaining free labels are paired arbitrarily, even across components, to have one active per pair. Let \(p_i,q_i\) be the numbers prescribed active and inactive in \(D_i\). Require
\[
 p_i\le 2,\qquad p_i-q_i\equiv 2b_i\pmod4. \tag{7.2}
\]
Thus the number of free labels there is even. We can split \textbf{exactly half} of these free labels into the active set in each component and meet every free pair constraint, while achieving the two trees. The resulting active count
\[
 b_i+(p_i-q_i)/2 \tag{7.3}
\]
is even.

To see this, temporarily remove the \(p_i\) active labels, padding the removal to two with arbitrary other labels. Use the local tree-pairing hypothesis on the remainder. Among its pairs retain as constraints just those consisting of two free labels. Pair the remaining free labels within \(D_i\) arbitrarily. We now have two perfect matchings of all free labels, the imposed one and this local one. Colour alternately around their even alternating circuits, including doubled edges. Use one colour as active. Every original tree pair has at most one active member, since prescribed actives were removed. Choose an inactive member for red and its partner for blue. Both are trees by the hypothesis. The padding labels are needed in neither tree.

One more rule, used below, costs two units of the bound on \(p_i\) but contributes zero to \(p_i-q_i\). In two different groups each having a label \(x_j\) in the same component \(i\) and a label \(y_j\) elsewhere (\(j=1,2\)), remove both \(x_j\) as if prescribed active for the tree construction. Count them as one active and one inactive for (7.2) and (7.3), leaving the free count even. Impose a free pair on \(y_1,y_2\). After the alternating colouring make \(x_j\) active precisely when \(y_j\) is inactive. Exactly one \(x_j\) is active. This is safe because both were removed before constructing the trees. All other labels in these groups will be paired within each group. In particular on two identical \(3+1\) contacts one may take \(x_j,y_j\) on opposite sides, charging either side for the two removals. Exactly one group then activates its singleton and connects the two sides. We call this the \textbf{exchange rule}.

\subsection{Proof for trees and for condition 3}\label{r5-proof-for-trees-and-for-condition-3}

Use a rooted tree as in the statement. Mark a parent-child edge if the sum of the \(b_i\) in the child's subtree is odd. The number of marked edges incident to \(i\) has parity \(b_i\), by subtraction of the child subtree sums, also at the root since \(\sum b_i\) is even (the remaining labels come in fours).

On each marked edge prescribe two active labels in the child and two inactive labels in the parent. One way is to use two distinct groups supported on this edge, prescribing one of each per group and pairing its remaining two labels. Another is to make all four prescriptions in a single \(2+2\) group. This contributes \(+2\) at the child and \(-2\) at the parent to \(p_i-q_i\). On unmarked edges there is no such transfer. Thus (7.2) holds, provided the exchange rule when needed is charged only to a child on an unmarked edge. All unspecified groups are freely paired within the group. In a \(2+2\) group we can guarantee a connection without cost by pairing within sides.

For condition 3, two groups with singleton in the child work immediately. On a marked edge the singleton is active in both, and on an unmarked edge use the exchange rule charged to the child. For two \(2+2\) groups, reserve one for the guaranteed connection and use the other for the transfer if marked. This proves condition 3.

Now suppose the support itself is a tree. No group meets three components, since that would give a triangle. Every tree edge has contacts of total weight at least six by (7.1) on its fundamental cut. A \(2+2\) contact has weight two and a \(3+1\) contact has weight one.

\begin{itemize}
\item
  If there is a \(2+2\) contact, reserve it for connection. The remaining weight is at least four, so if marked use another \(2+2\) or two \(3+1\) groups to transfer.
\item
  Otherwise there are at least six \(3+1\) groups. If unmarked, two have the same direction and the exchange rule applies. If marked and at least one singleton is in the child, include that group in the two used for the transfer. This guarantees connection.
\item
  The last possibility is a marked edge with all \(m\ge6\) singletons in the parent. Use two groups to transfer as usual. To verify connection, sum (7.3) on the child subtree. The active count is exactly half the labels there plus one, because transfers within the subtree cancel. Groups entirely inside it have exactly half active. Hence the \(m\) crossing groups have \(3m/2+1\) active labels inside and \(m/2-1>0\) active singletons outside. Any such singleton connects the two components.
\end{itemize}

Every tree edge therefore connects. The selection lemma finishes the proof, including the case \(h=2\).

\subsection{Three components, finite proof}\label{r5-three-components-finite-proof}

Use indices \(0,1,2\). A contact type is a sorted word of length four on these indices. Ignore constant words, which can always be paired freely. The twelve remaining types have weight vectors \(w_i=\min(a_i,4-a_i)\), with \(a_i\) the multiplicity of \(i\). By (7.1) all three coordinate sums are at least six. Retain an inclusion-minimal submultiset meeting those bounds. We test all four possible targets \(2(b_0,b_1,b_2)\bmod 4\) with coordinate sum zero modulo four, \textbf{even when extra groups were dropped}. Unused groups outside the test can be paired freely. Formula (7.2) uses the actual \(b_i\) throughout.

Here are complete details of the finite reduction used by \texttt{round5/three.py}.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  Recursively append a type in nondecreasing order only if it contributes to a currently deficient coordinate. Stop when all bounds hold and retain the word list if deletion of each individual word breaks some bound. This misses no minimal multiset, since every member of one contributes to a coordinate which would fail without it, hence was deficient at its insertion. The sum of positive deficiencies drops at each step. Take the lexicographically least sorted image over the six index permutations.
\item
  A state consists of the three removal costs (each at most two), three residues \(p_i-q_i\bmod 4\), and a three-bit mask of indices guaranteed to have a connection to some other index. The initial state is zero. Process one word at a time, adding costs and residues and taking the union of masks, dropping excess costs. A full mask gives connectivity because a disconnected graph on three vertices has an isolated vertex.
\item
  With no prescription, split the word into two free pairs. Pair the two copies of any index of multiplicity two together, guaranteeing a connection for that index. This works simultaneously for the two indices in a \(2+2\) word.
\item
  Alternatively prescribe \(k=1\) or \(2\) positions active and \(k\) other positions inactive, in all possible ways. Pair any remaining two positions. For counts \(a'_i\) prescribed active and \(b'_i\) prescribed inactive, add cost \(a'_i\) and residue \(a'_i-b'_i\). Set bit \(i\) if \(a'_i=1=a_i-b'_i\), since exactly one active label lies there. With only two indices in the word, any guaranteed connection sets both bits. A final option is to activate all four when no multiplicity exceeds two. Add the multiplicities to both costs and residues and mark all participating indices.
\item
  For each missing target try removing two identical \(3+1\) words and applying the exchange rule on them, charging either index. This initializes the state with cost two there, zero residues, and both bits set. Run the same recursion on the other words.
\end{enumerate}

The output is

\begin{verbatim}
9878 labelled minimal multisets, 1715 up to permutation
size        5   6   7   8   9  10  11  12
orbits     20 166 369 453 369 218  92  28
plain failures                 7 multisets, 9 targets in total
with exchange                  1 multiset, 1 target
exception                      6 x 0001, 6 x 1222, target (2,0,2)
other added types resolved     10
\end{verbatim}

The last test adds one copy of each of the other ten nonconstant types separately to the exception. In every case steps 2--4 suffice for its missing target. If the full input has none of these ten other types, the support is a tree, covered by \S\ref{r5-proof-for-trees-and-for-condition-3}. This is the only use of a computer in the theorem. The finite proof depends on the correctness of the displayed algorithm and its supplied implementation.

\subsubsection{\texorpdfstring{Prescribing parity on \(U\)}{Prescribing parity on U}}\label{r5-prescribing-parity-on-u}

Write \(w_i=|W\cap V(F_i)|\). Replace the residue in (7.2) by \(2(b_i+w_i)\) modulo four. The free count stays even, and (7.3) now has parity \(w_i\). In \S\ref{r5-proof-for-trees-and-for-condition-3} mark subtrees using \(b_i+w_i\) instead of \(b_i\). The sum of these integers is even, and the count on a marked subtree in the last case is still half plus one. In \S\ref{r5-three-components-finite-proof} the four targets tested already include the modified vector. At the blue tree step pair the symmetric difference of the current odd set and \(W\) in each component, which has even size by the new parity. Nothing else changes. In particular, odd sets on \(S\) are not claimed.

\subsection{Examples and scope}\label{r5-examples-and-scope}

\subsubsection{A checked Hamilton order}\label{r5-a-checked-hamilton-order}

\texttt{round5/example.py} realizes the exceptional contact pattern with \(9,6,9\) blocks of five points. Each block contains the paths in orders \(0,1,2,3,4\) and \(0,2,4,1,3\) translated to that block. Link consecutive blocks cyclically from last to first for each ordering, giving the doubled cycle on contraction. Internal path edges are grouped two of each colour with disjoint endpoints. The script performs a direct search for active sets with disjoint trees, implements the parity toggles and tour insertion, and checks the order including wraparound. It also computes vertex connectivity directly with NetworkX. The saved \texttt{round5/order.txt} lists all root edges in Hamilton order, one point and one triple vertex per line, so also specifies the root.

\begin{verbatim}
blocks [9, 6, 9] points 180 triples 240 root girth 6
selected external Counter({0: 10, 2: 10, 1: 4})
tour 476 Hamilton order 720 line connectivity 5
\end{verbatim}

\subsubsection{Arbitrarily large girth and arbitrary trees}\label{r5-arbitrarily-large-girth-and-arbitrary-trees}

Fix any finite tree on \(h\ge 2\) indices and any desired girth \(g\ge 6\). On each tree edge prescribe 16 groups with three labels at one endpoint and one at the other, eight with the majority at each end. Thus at index \(i\) the number of labels required is \(2b\) with \(b=16\deg(i)\), a multiple of eight with \(b\ge 16\); in particular \(b\) is even, as the pairing of opposite blocks below requires. Use a doubled \(b\)-cycle with one edge of each colour per position. Assign its \(2b\) labels to the prescribed slots in any order.

Replace each block by \(m\) points for \(m\) sufficiently large. In each colour separately traverse these points as a path and use the cycle edges to go from the last point of one path to the first of the next. Thus \(F_i\) is a union of two spanning cycles in the same cyclic block order. Pair the internal red path edges in each block bijectively with those of the diametrically opposite block. For each pair add a new point \(s\) and assign it this pair and two internal blue edges of the same component. Use every internal blue edge once. This gives the put-aside groups and the local hypothesis.

Here are details ensuring high girth in the incidence root. Initially make the two cycles on separate point sets, with each edge subdivided by its label vertex. Add the external \(s\) vertices adjacent to their four label vertices. This fixed graph has girth at least \(2g\) for large \(m\). Indeed consecutive external label vertices on either cycle are separated by a whole block traversal, and a cycle using external \(s\) must traverse between distinct external labels along one of the two cycles. Add the internal \(s\) vertices with just their first red incidence, one per internal red edge in one chosen block of each opposite pair. The following variable incidences remain.

\begin{itemize}
\item
  Match each such set of \(m-1\) internal \(s\) vertices to the red labels in the opposite block.
\item
  In each component match the two blue slots per internal \(s\) to the internal blue labels.
\item
  Within each block match the \(m\) red points bijectively to the \(m\) blue points. Eventually these last matching edges will be contracted.
\end{itemize}

All sets of variable edges grow with \(m\), and maximum degree before contraction is at most four. Start with arbitrary matchings. As long as a shortest cycle has length \(r<2g\), take a variable edge \(ab\) on it and another edge \(cd\) of the same matching set, both its ends at distance greater than \(2g\) from both ends of \(ab\). This is possible uniformly for large \(m\) by the degree bound (at most \(8\sum_{j=0}^{2g}4^j\) edges meet the forbidden balls). Order the ends by the two sides of that matching. Replace with \(ad,cb\). A new cycle using one new edge would need a long old path. Using both needs either long cross paths or old paths from \(a\) to \(b\) and \(c\) to \(d\) avoiding the removed edges, each of length at least \(r-1\). The latter gives length at least \(2r\). Hence the number of shortest cycles drops with no new cycle of length at most \(r\). This terminates with girth at least \(2g\). Contract the last matchings. Each cycle of the resulting root lifts to a cycle of at most twice its length, since each identified point requires at most one matching edge. The root is simple, has girth at least \(g\), and \(F_i\) has no parallel edges since these would give a 4-cycle in the root.

To verify 5-connectivity consider a cut with at least two points per side. Each split \(F\) edge costs a split triple independently of the location of \(s\). A split component costs at least four from its two cycles. Two split components suffice, as does a single component with more than four crossing edges.

If there is exactly one split component with four crossing edges, its two shores are intervals on both cycles. Suppose first each has at least two vertices in this component. Neither can have exactly two, since the two vertices would then be consecutive on both cycles, contrary to simplicity of \(F_i\). The shorter red interval, of length at most \(bm/2\) in vertices, contains an internal red edge. If it meets at most two blocks, the opposite block for that edge lies outside the interval. Otherwise it contains a whole block. The block opposite a whole contained block is disjoint from the interval, since reaching even its first vertex from the beginning of the contained block in that direction would require more than half the cycle. Thus in either case a put-aside group has an internal red edge on each shore. Whatever the side of its \(s\), this costs another split triple.

If the smaller part of the split component is a singleton, assign that component the side of its other vertices. If components now have different sides, some tree edge joins opposite sides. Among its 16 groups at most four use an \(F\) edge incident to the exceptional point. Every other group has an internal edge on each side, so the bound follows. If all components have the same assigned side, there must be an \(s\) on the singleton side. All four labels at this \(s\) split, and at most one of them was counted in the singleton boundary, since two would give a 4-cycle of the root through \(s\) and that point.

Finally if no component splits, opposite components again cost at least 16 via a tree edge. If all of \(U\) lies together, at least two \(s\) points lie across, costing eight. This proves the cut bound of \S\ref{r5-cut-observation}. The line graph is 5-regular and hence has connectivity exactly five.

\subsubsection{Relation to the cited theorems}\label{r5-relation-to-the-cited-theorems}

Minimum degree five excludes Kaiser and Vrána's minimum-degree-six theorem~\cite{KV12} and excludes 7-connectivity. Two root edges meeting at a point give adjacent line-graph vertices with just six external neighbours (two other edges at the point and two at each triple vertex). Removing these neighbours leaves this pair isolated and another edge elsewhere in the examples. Thus neither essential 9-connectivity~\cite{KV22} nor essential 8-connectivity~\cite{GLY23} holds. The Tutte-path formulation~\cite{KRV26} is an equivalence and is not used in the proof.

For large girth there are no repeated point pairs, and there are no ordinary links to start Theorem~\ref{thm:merge}. The degree-five vertices contain a large independent set by greedily taking disjoint root edges (each chosen edge eliminates at most six). Girth greater than 22 excludes the blocks of Theorem~\ref{thm:blocks} since their internal incidence graphs have cycles using at most 11 points, by the edge count. For the displayed \(S\), no triples remain untouched and the fixed-skip approach fails as shown in \S\ref{r5-model-and-results}. We have not ruled out other transversals or other choices of skipped points.

\section{Data and code}\label{sec:data}

The scripts and records cited above are in the public repository \url{https://github.com/jvvk/mathematics}, folder
\texttt{thomassen-five-connected}: paths such as \texttt{round1/verify.sh} are relative to its \texttt{verify/}
folder, the independent rechecks are in \texttt{verify/independent/}, and the literature search of 3 January 2027 is
in \texttt{checks/NOVELTY.md}. The finite certificates for Theorems~\ref{thm:blocks}
and~\ref{thm:transversal} were each reproduced by a second program sharing no code with the first: for
Theorem~\ref{thm:blocks}, $8$, $17{,}910$ and $2{,}792$ eligible blocks of sizes $5$, $8$, $11$ with no failure; for
Theorem~\ref{thm:transversal}, the same $9{,}878$ minimal contact multisets and the same single exceptional pattern,
which every one of the ten further contact types resolves. Planted errors in both checkers are detected.

\section*{Acknowledgement and use of AI}
The author used AI tools in this work. OpenAI's Codex (GPT-6.3-Astra), given the open question, the papers cited and
the results of earlier rounds, found the statements and proofs of Theorems~\ref{thm:alpha}--\ref{thm:transversal} in
five rounds and wrote the round scripts. Anthropic's Claude (Opus 5.5) checked the proofs of the theorems line by line (the connectivity arguments for
some example families, and the girth switching step of \S\ref{r2-examples-of-unbounded-girth-and-unbounded-component-count},
were read and accepted rather than re-derived), re-derived
the counting and refinement arguments, reproduced both finite certificates with independent programs and planted
errors, verified the example constructions, corrected one construction (the choice of majority sides in
\S\ref{r5-arbitrarily-large-girth-and-arbitrary-trees}), searched the literature, and assembled and edited the text,
which keeps much of Codex's wording. The author is responsible for the content.

\end{document}